\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[margin=28mm,top=26mm,bottom=27mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,microtype,booktabs,fancyhdr,xcolor,tikz}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{charcoal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Barany's question on flags and faces of polytopes: dimensions five and six},
 pdfauthor={Mack Grenfell},
 pdfsubject={Linear bounds for the number of complete flags in terms of the number of faces},
 pdfkeywords={convex polytope, complete flag, face numbers, flag numbers, hard Lefschetz theorem},
 linkcolor=charcoal,citecolor=charcoal,urlcolor=charcoal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\color{charcoal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{alemma}{Lemma}[section]
\newcommand{\R}{\mathbb R}
\newcommand{\EE}{\mathbb E}
\newcommand{\Hh}{\mathrm H}
\newcommand{\cL}{\mathcal L}
\newcommand{\cU}{\mathcal U}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\aff}{\operatorname{aff}}
\newcommand{\al}{\alpha}
\newcommand{\be}{\beta}

\newcommand{\dto}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-2.4ex plus -.4ex minus -.2ex}{1.1ex plus .2ex}{\normalfont\large\bfseries\color{charcoal}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-1.8ex plus -.3ex minus -.2ex}{.7ex plus .1ex}{\normalfont\normalsize\bfseries\color{charcoal}}}
\makeatother
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{22}{27}\selectfont\bfseries B\'ar\'any's question on flags and faces\\ of polytopes: dimensions five and six\par}
\vspace{8pt}
{\large Mack Grenfell\hfill{\normalsize 29 December 2026, version 3}\par}
\endgroup\vspace{11pt}
\noindent
\begingroup\small\textbf{Abstract.}
Let $F(P)$ be the number of complete flags of a convex $d$-polytope $P$ and $N(P)$ the number of its nonempty faces. B\'ar\'any asked whether $F(P)\le C_dN(P)$ for a constant $C_d$ depending only on $d$. This is known for $d\le4$. We prove it for $d=5$ and $d=6$. In dimension five $F\le432f_2$, where $f_2$ is the number of polygonal faces, and $F<204N$. The proof counts one set of incidences by two families of planar graphs. In dimension six $F\le10^{17}N$. Here the main tool is an inequality for five-polytopes: any set of polygonal faces is at most four times as large as the set of their edges. We prove it with Karu's hard Lefschetz theorem for nonrational polytopes, and a second time from first principles. If the linear bound failed, this inequality would be nearly an equality at most places, and that forces two incompatible patterns of truncated tetrahedra. The question remains open for every $d\ge7$. There we prove weaker bounds: $F=O(N^{4/3})$ for $d=7$, and $F=O_d(N^{c_d})$ with an explicit $c_d<2$ for every $d$. Lean checks both bounds in dimension five and the bounds for general $d$. It checks $F\le10^{17}N$ in dimension six assuming $f_2\le4f_1$ for every five-polytope. That input is proved on paper only.
\par\endgroup

\section{Results}\label{s:results}

A \emph{complete flag} of a convex $d$-polytope $P$ is a chain of nonempty proper faces, one of each dimension $0,1,\dots,d-1$. Let $F(P)$ be the number of complete flags and $N(P)$ the number of nonempty faces, including $P$ itself. B\'ar\'any asked whether for each $d$ there is a constant $C_d$ with
\begin{equation}\label{e:question}
 F(P)\le C_d\,N(P)\qquad\text{for every $d$-polytope $P$.}
\end{equation}
The question is recorded by Kalai \cite{kalaiblog}, \cite[Problem~20]{birthday}. For simplicial and simple polytopes it has a positive answer with $C_d=d!$.

Bondarenko and Poliakova \cite{bp} recently studied the question for general polytopes. They note that \eqref{e:question} holds for $d\le4$, with $F<12N$ for $d=4$, and they prove $F=O(N^{4/3})$ for $d=5$ and
\[
 F(P)\le d!\,(6\sqrt3)^{-d}\,N(P)^4\qquad\text{for all }d .
\]
They also mention, without details, that a modification of their argument gives the exponent $2$. The flag upper bound theorem of Bayer and Billera \cite{bb} gives $F=O_d(N^{\lfloor d/2\rfloor})$, as they point out. In this paper we settle dimensions five and six.

\begin{theorem}\label{t:five}
Every convex five-polytope satisfies $F(P)\le432\,f_2(P)$ and $F(P)<204\,N(P)$.
\end{theorem}

\begin{theorem}\label{t:six}
Every convex six-polytope satisfies $F(P)\le10^{17}N(P)$.
\end{theorem}

We have made no attempt to find a good constant in Theorem~\ref{t:six}. The main step is the following inequality. Here and below a \emph{polygon} of a polytope is a face of dimension two, and $f_i$ is the number of faces of dimension $i$.

\begin{theorem}\label{t:polygons}
Let $\cU$ be a set of polygons of a convex five-polytope. Then $|\cU|\le4\,|\partial\cU|$, where $\partial\cU$ is the set of all edges of members of $\cU$. In particular $f_2\le4f_1$.
\end{theorem}

The proof in Section~\ref{s:polygons} is short and uses Karu's hard Lefschetz theorem for nonrational polytopes \cite{karu}. Another proof, in Appendix~\ref{s:elementary}, is longer and uses only linear algebra and elementary facts on polytopes. So Theorem~\ref{t:six} does not depend on \cite{karu}.

The factor four is best possible. For a simplicial five-polytope $f_2=4f_1-10f_0+20$ by the Dehn--Sommerville equations, and the cyclic polytopes have $f_1=\binom{f_0}2$, so $f_2/f_1$ tends to $4$ for them.

For $d\ge7$ we do not know whether \eqref{e:question} holds. We have the following weaker bounds. We write $f_{ij}$ for the number of pairs of a face of dimension $i$ and a face of dimension $j$ containing it.

\begin{theorem}\label{t:seven}
Every convex seven-polytope satisfies $f_{23}\le F\le10368\,f_{23}$ and $F=O(N^{4/3})$.
\end{theorem}

So in dimension seven the question is equivalent to a linear bound for the number of incidences between polygons and three-dimensional faces.

\begin{theorem}\label{t:single}
Let $P$ be a convex $d$-polytope with $d\ge3$, let $r=d+1$ and $2\le x\le r-2$. Put $a=(r-1)(r-2)$ and $D=2x(r-x)-2$. Then
\[
 F(P)^{D}\le(4\,r!)^{a+D}\,f_{x-1}(P)^{a}.
\]
For $x=\lfloor r/2\rfloor$ this gives $F(P)=O_d(N(P)^{c_d})$ with $c_d=2-\frac6{d+3}$ if $d$ is odd and $c_d=2-\frac{6d-8}{d^2+2d-4}$ if $d$ is even.
\end{theorem}

The exponents $c_d$ for $d=7,8,9,10$ are $\frac75,\frac{28}{19},\frac32,\frac{45}{29}$, and $c_3=1$. For $d=4,5,6,7$ the bound is weaker than the other results. A version for lattices needs no geometry.

\begin{theorem}\label{t:lattice}
Let $\Lambda$ be a finite graded lattice of rank $r\ge4$ in which every interval of rank two has exactly two elements strictly between its ends. Then $\Lambda$ has at most $r!\,|\Lambda|^{2-1/(r-3)}$ maximal chains.
\end{theorem}

The face lattice of a $d$-polytope has this property with $r=d+1$ and $|\Lambda|=N+1$. For $d\ge4$ the exponent $2-\frac1{d-2}$ is larger than $c_d$.

\begin{center}\small
\begin{tabular}{@{}llll@{}}
\toprule
dimension & stated in \cite{bp} & this paper & proof\\
\midrule
$\le4$ & $O(N)$ & &\\
$5$ & $O(N^{4/3})$ & $F<204N$ & Section~\ref{s:five}, both bounds in Lean\\
$6$ & $O(N^3)$, exponent $2$ mentioned & $O(N)$ & Sections~\ref{s:polygons}--\ref{s:cells}, Appendix~\ref{s:elementary},\\
 & & & in Lean if $f_2\le4f_1$ in dimension $5$\\
$7$ & same & $O(N^{4/3})$ & Section~\ref{s:seven}\\
$\ge8$ & $O(N^4)$, exponent $2$ mentioned & $O(N^{c_d})$, $c_d<2$ & Section~\ref{s:single}, in Lean\\
\bottomrule
\end{tabular}
\end{center}

\smallskip
We use standard facts on polytopes. If $X\subset Y$ are faces, the \emph{face figure} $Y/X$ is a polytope of dimension $\dim Y-\dim X-1$ whose face lattice is the interval $[X,Y]$. We write $X<Y$ for strict inclusion. A polar polytope $P^\circ$ has the opposite face lattice, so $F$ and $N$ do not change under polarity. A planar simple graph with $v$ vertices has at most $3v$ edges, and at most $2v$ if it is bipartite. For $v\ge3$ the first bound can be improved to $3v-6$. In a three-polytope this gives $f_1\le3f_0$ and $f_1\le3f_2$, and also $f_2\le2f_0$ and $f_0\le2f_2$.

\section{Dimension five}\label{s:five}

Let $P$ be a five-polytope. Let $E$ be the number of pairs $(e,R)$ of an edge $e$ and a three-dimensional face $R>e$. Exactly two polygons lie strictly between $e$ and $R$. A complete flag through $e$ and $R$ is given by an endpoint of $e$, one of these two polygons and one of the two facets that contain $R$. So
\begin{equation}\label{e:F8E}
 F(P)=8E .
\end{equation}
For a polygon $T$ let $p_T$ be the number of its edges and $q_T$ the number of three-dimensional faces that contain it. Both are at least three. Put
\[
 A=\sum_Tp_T,\qquad B=\sum_Tq_T,\qquad M=\sum_T\min(p_T,q_T).
\]
Counting the triples $e<T<R$ in two ways gives $\sum_Tp_Tq_T=2E$.

Regard each pair $(e,R)$ as an edge that joins the two polygons between $e$ and $R$. We group these edges in two ways.
\begin{itemize}\setlength{\itemsep}{1pt}
\item For fixed $e$ we get the graph of the three-polytope $P/e$. Its vertices are the polygons $T>e$. Over all $e$ these graphs have $A$ vertices together.
\item For fixed $R$ we get the graph of the polar of $R$. Its vertices are the polygons $T<R$. Over all $R$ these graphs have $B$ vertices together.
\end{itemize}
All these graphs are simple and planar. So $E\le3A$ and $E\le3B$, and
\begin{equation}\label{e:2E}
 2E\le3(A+B).
\end{equation}

Call $T$ \emph{red} if $p_T\ge q_T$ and \emph{blue} otherwise. Count the pairs $(e,R)$ that join two red polygons in the second grouping and those that join two blue polygons in the first. By planarity there are at most $3\sum_{T\text{ red}}q_T+3\sum_{T\text{ blue}}p_T=3M$ of them. The remaining pairs join a red and a blue polygon. They form bipartite planar graphs in both groupings, so there are at most $\min(2A,2B)\le A+B$ of them. Hence
\begin{equation}\label{e:color}
 E\le3M+A+B .
\end{equation}
For $3\le p\le q$ we have $pq+36-6p-3(p+q)=(p-6)^2+(p-3)(q-p)\ge0$. By symmetry
$6\min(p,q)+3(p+q)\le pq+36$ for all $p,q\ge3$. Summing over the polygons and using \eqref{e:color} gives
\[
 6M+3(A+B)\le2E+36f_2\le6M+2(A+B)+36f_2 ,
\]
so $A+B\le36f_2$. By \eqref{e:2E} $E\le54f_2$, and \eqref{e:F8E} gives $F\le432f_2$.

For the second bound we keep the constants in \eqref{e:2E}. All the graphs belong to three-polytopes, so $E\le3A-6f_1$ and $E\le3B-6f_3$. This gives $2E\le108f_2-6(f_1+f_3)$ and $F\le432f_2-24(f_1+f_3)$. Put $s=f_0+f_4\ge12$. Euler's formula says $f_1+f_3=f_2+s-2$. So $N=2f_2+2s-1$, and
\[
 F\le408f_2-24(s-2)=204N+252-432s<204N .
\]
This proves Theorem~\ref{t:five}.\hfill$\square$

\medskip
The argument uses little geometry. We record a version for manifolds. In a \emph{face-to-face polyhedral complex} the cells are convex polytopes and any two meet in a common face or not at all.

\begin{corollary}
Let $X$ be a finite face-to-face polyhedral complex whose underlying space is a closed topological four-manifold. The number of chains of cells with one cell of each dimension $0,\dots,4$ is at most $432f_2(X)$. In particular this holds for polyhedral four-spheres.
\end{corollary}
\begin{proof}
Each three-dimensional cell $R$ lies in exactly two four-dimensional cells, so again the number of chains is $8E$. The graphs for fixed $R$ are as before. Fix an edge $e$ with an endpoint $v$. In the barycentric subdivision of $X$ consider the link of the simplex with vertices $v$ and $e$. It is the order complex of the cells strictly above $e$, and it is a homology manifold of dimension two with the homology of a sphere. So it is a triangulated two-sphere. The graph for fixed $e$, with each edge subdivided once, lies in it. The graph has no loops, and it has no double edges, since two different three-dimensional cells cannot share two different polygons. So the graph is simple and planar. The cells above a polygon $T$ form a circle in which three- and four-dimensional cells alternate. Two different four-dimensional cells cannot share two different three-dimensional cells, so $q_T\ge3$. Now the proof of $F\le432f_2$ applies without change.
\end{proof}

\section{Polygons and edges of a five-polytope}\label{s:polygons}

We prove Theorem~\ref{t:polygons}. Let $Q\subset\R^5$ be a five-polytope with the origin in its interior and with vertices $v_i$. Let $\Delta$ be the complete fan of the cones over the proper faces of $Q$. The gauge $h$ of $Q$ is linear on each cone of $\Delta$, and $h(v_i)=1$. It is the support function of the polar $Q^\circ$, and $\Delta$ is the normal fan of $Q^\circ$. So $\Delta$ is a projective fan and $h$ is strictly convex on it. No rationality is assumed.

\subsection{The theorem of Karu}

Let $\cL$ be the minimal extension sheaf of $\Delta$, also called the equivariant intersection cohomology sheaf \cite[\S1.2]{karu}. It is a sheaf of graded modules over the sheaf of conewise polynomial functions, where the open sets are the subfans. We give linear forms the degree one. In \cite{karu} they have degree two. The sheaf is characterized up to isomorphism by three properties.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[(a)] At the zero cone its stalk is $\R$.
\item[(b)] The stalk $\cL_\sigma$ at a cone $\sigma$ is a free module over the ring $\Sym((\Span\sigma)^*)$ of polynomials on $\Span\sigma$.
\item[(c)] The restriction $\cL_\sigma\to\cL(\partial\sigma)$ becomes an isomorphism after division by the ideal generated by the linear forms on $\Span\sigma$.
\end{enumerate}
By (c) and Nakayama's lemma the restriction from $\cL_\sigma$ to $\cL(\partial\sigma)$ is surjective. Adding cones in the order of their dimension, one sees that every section over a subfan extends to $\Delta$. The restriction of $\cL$ to a subfan is the minimal extension sheaf of the subfan.

Let $S=\Sym((\R^5)^*)$, and let $S_+$ be the ideal of polynomials without constant term. The module $IH(\Delta)=\cL(\Delta)/S_+\cL(\Delta)$ is graded, and $h$ acts on it. Karu proved \cite[Theorem~0.1]{karu} that for a projective fan of dimension $n$ and a strictly convex conewise linear $h$, multiplication by $h^i$ is an isomorphism from degree $n-i$ to degree $n+i$ for each $i>0$, in his grading. We use this for $n=5$ and $i=1$. In our grading it says that $h$ maps $IH(\Delta)_2$ onto $IH(\Delta)_3$. Since $S_j=S_1S_{j-1}$ for $j\ge1$, the part of degree three of $S_+\cL(\Delta)$ is $S_1\cL(\Delta)_2$. So
\begin{equation}\label{e:karu}
 \cL(\Delta)_3=S_1\,\cL(\Delta)_2+h\,\cL(\Delta)_2 .
\end{equation}

\subsection{The sheaf on the polygons}

Let $\Gamma$ be the subfan of all cones of dimension at most three, that is, of the cones over the faces of dimension at most two. Triangulate each polygon of $Q$ by the diagonals from one of its vertices. This gives a simplicial subdivision $\Gamma'$ of $\Gamma$ with the same rays. The next statement is a case of a description by Braden \cite[\S2.8]{braden}. We include a proof.

\begin{lemma}\label{l:local}
The sheaf on $\Gamma$ whose sections over a subfan are the piecewise polynomial functions with respect to $\Gamma'$ is the minimal extension sheaf of $\Gamma$.
\end{lemma}
\begin{proof}
On a simplicial fan the ring of piecewise polynomial functions has a basis of monomials. For a ray through $v_i$ let $x_i$ be the piecewise linear function with $x_i(v_j)=\delta_{ij}$. On each cone these functions are the ray coordinates or zero. So the monomials in the $x_i$ whose support spans a cone form a basis.

Property (a) is clear, and for cones of dimension one and two the subdivision is trivial and (b) and (c) follow at once from this basis. Let $\sigma$ be the cone over an $m$-gon. Its subdivision consists of $m-2$ cones in a row. A piecewise polynomial function on it is determined as follows. Choose a polynomial on the first cone. At each step to the next cone add an arbitrary multiple of the linear form that vanishes on the plane between the two cones. Cones that are not neighbours in the row meet only in the ray through the common vertex of the diagonals, where the values agree already. So the stalk is free with one generator of degree zero and $m-3$ generators of degree one. This is (b).

For (c) let $I$ be the ideal generated by the linear forms on $\Span\sigma$, and number the vertices of the polygon cyclically. The restriction to the boundary is surjective since the functions $x_i$ on $\partial\sigma$ extend to $\sigma$. So it is enough to compare dimensions modulo $I$. For $\sigma$ they are $1$ and $m-3$ in degrees zero and one, and $0$ in higher degrees. On the boundary they are $1$ and $m-3$ in degrees zero and one, since the three-dimensional space of linear forms restricts injectively. In degree two the boundary has the basis $x_i^2$, $x_ix_{i+1}$. For a linear form $l$ on $\Span\sigma$ we have
\[
 x_i\,l=l(v_{i-1})\,x_{i-1}x_i+l(v_i)\,x_i^2+l(v_{i+1})\,x_ix_{i+1}.
\]
Three consecutive vertices of a polygon in a plane that misses the origin are linearly independent, so the three coefficients can be prescribed. Hence $I$ contains all monomials of degree two and with them everything of higher degree. The dimensions agree, and (c) follows.
\end{proof}

By the uniqueness of the minimal extension sheaf we may take $\cL(\Gamma)=B$, the ring of piecewise polynomial functions on $\Gamma'$, as a module over the conewise polynomials on $\Gamma$. The restriction $\cL(\Delta)\to B$ is surjective and commutes with linear forms and with $h$. So \eqref{e:karu} gives
\begin{equation}\label{e:B3}
 B_3=S_1B_2+hB_2 .
\end{equation}

\subsection{Four equations for each edge}

Put $u_i=(v_i,1)\in\R^6$. On $\Gamma'$ a linear form $l$ equals $\sum_il(v_i)x_i$, and $h=\sum_ix_i$. So a linear form $\lambda$ on $\R^6$ acts on $B$ as multiplication by $\sum_k\lambda(u_k)x_k$, and \eqref{e:B3} says that every element of $B_3$ is a sum of products of such functions with elements of $B_2$. In what follows an edge of the triangulations is an edge of $Q$ or a diagonal.

\begin{lemma}\label{l:inject}
Let a real number $w_{ijk}$ be given for each triangle $v_iv_jv_k$ of the triangulations. Then there are linear forms $c_{ij}=c_{ji}$ on $\R^6$, one for each edge $v_iv_j$ of the triangulations, such that $c_{ij}(u_i)=c_{ij}(u_j)=0$ and
\begin{equation}\label{e:weak}
 c_{ij}(u_k)+c_{jk}(u_i)+c_{ki}(u_j)=w_{ijk}\qquad\text{for each triangle }v_iv_jv_k .
\end{equation}
\end{lemma}
\begin{proof}
The monomials $x_i^3$, $x_i^2x_j$ and $x_ix_jx_k$ for the edges and triangles are a basis of $B_3$. Write the element $\sum w_{ijk}x_ix_jx_k$ of $B_3$ as in \eqref{e:B3}, and collect the terms that contain the monomials $x_i^2$ and $x_ix_j$ of $B_2$. This gives linear forms $a_i$ and $b_{ij}=b_{ji}$ on $\R^6$ with
\[
 \sum w_{ijk}\,x_ix_jx_k=\sum_ix_i^2\sum_ka_i(u_k)x_k+\sum_{ij}x_ix_j\sum_kb_{ij}(u_k)x_k .
\]
Comparing the coefficients of $x_i^3$, $x_i^2x_j$ and $x_ix_jx_k$ we get
\[
 a_i(u_i)=0,\qquad b_{ij}(u_i)+a_i(u_j)=0,\qquad b_{ij}(u_k)+b_{jk}(u_i)+b_{ki}(u_j)=w_{ijk}.
\]
Let $\lambda_0$ be the last coordinate on $\R^6$, so that $\lambda_0(u_k)=1$ for all $k$. Put
\[
 c_{ij}=b_{ij}-a_i-a_j+\bigl(a_i(u_j)+a_j(u_i)\bigr)\lambda_0 .
\]
Then $c_{ij}(u_i)=b_{ij}(u_i)-a_j(u_i)+a_i(u_j)+a_j(u_i)=0$, and $c_{ij}(u_j)=0$ by symmetry. In the sum on the left of \eqref{e:weak} each of the six numbers $a_i(u_j)$ with $i\ne j$ in the triangle occurs once with each sign. So the sum is $w_{ijk}$.
\end{proof}

This is dual to an argument of Lee on the extension of stresses \cite[Theorem~10]{lee}.

\begin{proof}[Proof of Theorem~\ref{t:polygons}]
Let $\cU$ be a set of polygons of $Q$. Consider only the triangles in the polygons of $\cU$ and the edges of these triangles. By Lemma~\ref{l:inject} the forms $c_{ij}$ can be chosen such that the left sides of \eqref{e:weak} take any prescribed values. We count how many parameters the forms contribute. For an edge of $Q$ the form $c_{ij}$ vanishes on the two linearly independent vectors $u_i,u_j$, so it has at most $6-2=4$ parameters. A diagonal of a polygon $T$ lies in no other polygon, since $T$ is the smallest face that contains it. So $c_{ij}$ is evaluated in \eqref{e:weak} only at vectors $u_k$ for vertices of $T$. These span a space of dimension three that contains $u_i$ and $u_j$, and only one parameter matters. A member of $\cU$ with $m$ vertices has $m-2$ triangles and $m-3$ diagonals. Hence
\[
 \sum_{T\in\cU}(f_0(T)-2)\le4\,|\partial\cU|+\sum_{T\in\cU}(f_0(T)-3),
\]
which is the assertion.
\end{proof}

\subsection{A second proof, in general form}

The following proposition contains Theorem~\ref{t:polygons} as the case $m=5$, $k=3$. Its proof does not use Section~3.3, but it uses more about the sheaf $\cL$. The proposition is not needed for the other theorems. A proof of Theorem~\ref{t:polygons} without sheaves and without the theorem of Karu is in Appendix~\ref{s:elementary}.

\begin{proposition}\label{p:tor}
Let $Q$ be a convex $m$-polytope and let $k\ge2$ be an integer with $m/2<k\le m$. Let $\cU$ be a set of faces of $Q$ of dimension $k-1$ and $\partial\cU$ the set of all faces of dimension $k-2$ of members of $\cU$. Then $|\cU|\le(m+2-k)\,|\partial\cU|$.
\end{proposition}
\begin{proof}
Define $\Delta$, $h$ and $\cL$ for $Q\subset V=\R^m$ as before. The ring $S'=\Sym(V^*\oplus\R)$ acts on $\cL$, where the last variable acts by $h$. For a graded $S'$-module $M$ let $T_i(M)$ be the part of degree $k$ of $\Tor_i^{S'}(M,\R)$. Let $\Gamma$ be the subfan of the cones over members of $\cU$ and their faces.

By Karu's theorem $h^{2k-m}$ maps $IH(\Delta)_{m-k}$ onto $IH(\Delta)_k$. So $h\,IH(\Delta)_{k-1}=IH(\Delta)_k$, which means $T_0(\cL(\Delta))=0$. The restriction $\cL(\Delta)\to\cL(\Gamma)$ is surjective and $T_0$ is right exact. So $T_0(\cL(\Gamma))=0$.

For a cone $\sigma$ let $\cL(\sigma,\partial\sigma)$ be the kernel of $\cL_\sigma\to\cL(\partial\sigma)$. By relative Poincar\'e duality \cite[\S\S1.6, 4.3]{karu} it is a free module over $\Sym((\Span\sigma)^*)$, and its generators of degree $\dim\sigma-j$ correspond to the generators of $\cL_\sigma$ of degree $j$. The latter have degree at least zero, and exactly one has degree zero. So the generators of $\cL(\sigma,\partial\sigma)$ have degree at most $\dim\sigma$, and exactly one has degree $\dim\sigma$. Since $h$ is linear on $\sigma$, the ring $\Sym((\Span\sigma)^*)$ is the quotient of $S'$ by $m+1-\dim\sigma$ linearly independent linear forms. By the Koszul resolution a generator of degree $g$ contributes one dimension to $\Tor_0$ in degree $g$ and $m+1-\dim\sigma$ dimensions to $\Tor_1$ in degree $g+1$, and nothing else to these two.

Let $M$ be the module of sections over the cones of $\Gamma$ of dimension at most $k-1$, and let $J$ be the kernel of $\cL(\Gamma)\to M$. Then $J$ is the direct sum of the modules $\cL(\sigma,\partial\sigma)$ for the cones $\sigma$ over members of $\cU$, so $\dim T_0(J)=|\cU|$. The exact sequence $T_1(M)\to T_0(J)\to T_0(\cL(\Gamma))=0$ gives $|\cU|\le\dim T_1(M)$. Restrict $M$ successively to the cones of dimension at most $k-2$, $k-3$, and so on. The kernels are direct sums of modules $\cL(\sigma,\partial\sigma)$ with $\dim\sigma\le k-1$. By exactness $\dim T_1(M)$ is at most the sum of the dimensions of $T_1$ of all these modules. Only generators of degree $k-1$ contribute. These occur only for $\dim\sigma=k-1$, one for each such cone, and each contributes $m+1-(k-1)$. The cones of dimension $k-1$ in $\Gamma$ are the cones over $\partial\cU$.
\end{proof}

\section{Dimension six: counting}\label{s:count}

Let $P$ be a convex six-polytope. We use the letters
\[
\begin{array}{r@{\qquad}cccccc}
\text{face}&v&e&T&R&D&H\\
\text{dimension}&0&1&2&3&4&5
\end{array}
\]
for faces of these dimensions, also in sums. Polarity exchanges $v,e,T$ with $H,D,R$. By the \emph{dual} of a statement we mean the same statement for the polar polytope $P^\circ$.

For a polygon $T$ let $p_T$ be the number of its vertices and $d_T$ the number of three-dimensional faces $R>T$. For a three-dimensional face $R$ let $q_R$ be the number of vertices of the polygon $P/R$ and $d_R$ the number of polygons $T<R$. Polarity exchanges $p_T$ with $q_R$ and $d_T$ with $d_R$. The figure $P/T$ is a three-polytope with $d_T$ vertices, and $R$ is a vertex of degree $q_R$ in it. So
\[
 p_T\ge3,\quad q_R\ge3,\quad d_T\ge4,\quad d_R\ge4 .
\]
Put $I=f_{23}=\sum_Td_T=\sum_Rd_R$. For $T<R$ there are $2p_T$ ways to choose $v<e<T$ and $2q_R$ ways to choose $R<D<H$. So
\begin{equation}\label{e:FS}
 F(P)=4\sum_{T<R}p_Tq_R .
\end{equation}
For fixed $R$ we have $\sum_{T<R}p_T=2f_1(R)\le6d_R$, and dually $\sum_{R>T}q_R\le6d_T$ for fixed $T$. In particular $36I\le F(P)\le144I$, so Theorem~\ref{t:six} is equivalent to a linear bound for $I$. We write $N=N(P)$. The constants below are not optimized. They are recorded only to make the bound explicit.

\subsection{A planar count}

Theorem~\ref{t:polygons} applies to the five-polytope $P/v$, whose edges and polygons are the $T$ and the $R$ that contain $v$. Summing over $v$ we get
\begin{equation}\label{e:f03}
 f_{03}\le4f_{02},\qquad\text{and dually}\qquad f_{25}\le4f_{35}.
\end{equation}

\begin{lemma}\label{l:planar}
Let $\cU$ be a set of polygons of $P$, and for $v<R$ let $a(v,R)$ be the number of $T\in\cU$ with $v<T<R$. Then, with $x_+=\max(x,0)$,
\[
 \sum_{v<R}(a(v,R)-1)_+\le6\sum_{T\in\cU}d_T .
\]
\end{lemma}
\begin{proof}
Fix $R$. In the polar $R^\circ$ the polygons $T<R$ are vertices and the vertices $v$ of $R$ are facets. Mark the vertices of $R^\circ$ that belong to $\cU$. In each facet of $R^\circ$ that has marked vertices join them by a tree whose arcs run in the interior of the facet, except for their ends, and do not cross. The tree in the facet $v$ has $(a(v,R)-1)_+$ arcs. All arcs together form a plane graph without loops on the marked vertices. Two vertices of $R^\circ$ lie together in at most two facets, since two polygons of $R$ share at most two vertices. So at most two arcs join the same pair, and the number of arcs is at most $2\cdot3$ times the number of marked vertices. This proves
\begin{equation}\label{e:oneR}
 \sum_{v<R}(a(v,R)-1)_+\le6\,|\{T\in\cU:T<R\}|\qquad\text{for each }R ,
\end{equation}
where the sum is over the vertices $v$ of $R$. Sum over $R$. Each $T\in\cU$ is counted $d_T$ times.
\end{proof}

\subsection{Most polygons have a tetrahedral figure}

\begin{lemma}\label{l:conc}
We have
\begin{gather*}
 4f_{02}-24f_2\le f_{03}\le4f_{02},\qquad \sum_{p_T>3}d_T\le240f_3,\\
 \sum_{p_T>3}p_T(d_T-4)\le1440f_3+12f_2\le1452N,
\end{gather*}
and the dual inequalities.
\end{lemma}
\begin{proof}
Fix $R$, and let $\cU$ be the set of all $T<R$ with $p_T>6$. By \eqref{e:oneR}
\[
 \sum_{T\in\cU}p_T=\sum_{v<R}a(v,R)\le f_0(R)+6\,|\cU|,\qquad\text{so}\qquad\sum_{T<R}(p_T-6)_+\le f_0(R).
\]
Multiply this by $5$ if $q_R=3$ and by $4$ if $q_R>3$, and add over all $R$. On the right we get $5f_{03}-G$ with $G=\sum_{q_R>3}f_0(R)$. On the left $(p_T-6)_+$ occurs with a factor of at least $20$ for each $T$. Indeed, if $d_T=4$, then the three-polytope $P/T$ has four vertices, so it is a tetrahedron, all $R>T$ have $q_R=3$, and the factor is $4\cdot5$. If $d_T\ge5$, the factor is at least $4d_T\ge20$. Since $(p_T-6)_+\ge p_T-6$, we get
\[
 20f_{02}-120f_2\le5f_{03}-G\le20f_{02}-G ,
\]
where the last step is \eqref{e:f03}. So $f_{03}\ge4f_{02}-24f_2$ and $G\le120f_2$. By planarity $\sum_{q_R>3}d_R\le2G\le240f_2$. The dual of this is the second assertion.

Now let $\cU=\{T:p_T>3\}$ in Lemma~\ref{l:planar}. We have $\sum_{v<R}a(v,R)=\sum_{T\in\cU}p_Td_T$, and at most $f_{03}$ pairs $v<R$ have $a(v,R)\ge1$. So
\[
 \sum_{p_T>3}p_Td_T\le f_{03}+6\sum_{p_T>3}d_T\le4f_{02}+1440f_3 .
\]
Since $f_{02}\le\sum_{p_T>3}p_T+3f_2$, the third assertion follows.
\end{proof}

\subsection{Two kinds of marks}\label{s:marks}

We mark some polygons and some three-dimensional faces.
\begin{itemize}\setlength{\itemsep}{1pt}
\item $T$ has the mark $\al$ if $p_T>3$ and $d_T=4$. Put $U=\sum_{T\text{ marked }\al}p_T$.
\item $R$ has the mark $\be$ if $q_R>3$ and $d_R=4$. Put $V=\sum_{R\text{ marked }\be}q_R$.
\end{itemize}
Polarity exchanges the two marks. If $T$ has the mark $\al$, then $P/T$ is a tetrahedron, so $q_R=3$ for all $R>T$. Dually $R$ is a tetrahedron if it has the mark $\be$, and then $p_T=3$ for all $T<R$. In particular a marked $T$ is never contained in a marked $R$.

We compare all counts with $I$. Put
\[
 A=\sum_{T<R}p_T=\sum_Tp_Td_T,\qquad B=\sum_{T<R}q_R=\sum_Rq_Rd_R,\qquad S=\sum_{T<R}p_Tq_R,
\]
and $\gamma=\sum_T(p_T-3)(d_T-4)$. By Lemma~\ref{l:conc} $0\le\gamma\le1452N$. Expanding the product we get
\begin{equation}\label{e:A}
 A+12f_2=3I+4f_{02}+\gamma .
\end{equation}
Next, from $p_Tq_R=9+3(p_T-3)+3(q_R-3)+(p_T-3)(q_R-3)$ we get
\begin{equation}\label{e:S}
 S=3A+3B-9I+X,\qquad X=\sum_{T<R}(p_T-3)(q_R-3).
\end{equation}
For fixed $T$ the three-polytope $P/T$ has $d_T$ vertices, so $\sum_{R>T}q_R\le6d_T-12$ and $\sum_{R>T}(q_R-3)\le3(d_T-4)$. Hence $0\le X\le3\gamma$.

\begin{lemma}\label{l:UV}
We have
\begin{gather*}
 I-12N\le4f_{02}\le I+1504N,\qquad 4U\ge I-5840N,\\
 A\le4I+2956N,\qquad 0\le X\le4356N,\qquad S\le15I+22092N,
\end{gather*}
and the dual inequalities, in particular $4f_{35}\le I+1504N$, $4V\ge I-5840N$ and $B\le4I+2956N$.
\end{lemma}
\begin{proof}
The bound for $X$ is clear. Euler's formula for each $R$, with $\sum_Rf_1(R)=A/2$, gives
\begin{equation}\label{e:eulerR}
 2f_{03}+2I=A+4f_3 .
\end{equation}
With \eqref{e:A} this is $2f_{03}=I+4f_{02}+\gamma-12f_2+4f_3$. By Lemma~\ref{l:conc} the left side is at most $8f_{02}$ and at least $8f_{02}-48f_2$. So
\[
 I-12f_2\le4f_{02}\le I+\gamma+36f_2+4f_3 .
\]
This gives the first assertion, and with \eqref{e:A} the bound for $A$. An unmarked $T$ is a triangle or has $p_T>3$ and $d_T\ge5$, and in the second case $p_T\le p_T(d_T-4)$. So $4f_{02}-4U\le12N+4\cdot1452N$, which gives the bound for $U$. The bound for $S$ follows from \eqref{e:S}.
\end{proof}

\subsection{The polygons \texorpdfstring{$D/e$}{D/e} are almost all triangles}

For $e<D$ let $\ell(e,D)$ be the number of sides of the polygon $D/e$.

\begin{lemma}\label{l:excess}
Put $E=\sum_{e<D}(\ell(e,D)-3)$. Then
\[
 E+3f_{05}=3(f_{02}+f_{35})-\tfrac32I+\tfrac12X-6(f_1-f_0+f_3)\le4440\,N .
\]
In particular $E\le4440N$. Moreover $2f_{14}\le5I+7364N$.
\end{lemma}
\begin{proof}
There are $2\ell(e,D)$ chains $e<T<R<D$ for given $e$ and $D$, and $p_Tq_R$ such chains for given $T$ and $R$. So $\sum\ell(e,D)=S/2$ and $E=S/2-3f_{14}$. Since $\ell\ge3$, we have $2f_{14}\le S/3$, and the last assertion follows from Lemma~\ref{l:UV}. Euler's formula for the five-polytope $P/v$, summed over $v$, gives
\[
 f_{04}=2f_1-2f_0-f_{02}+f_{03}+f_{05}.
\]
Euler's formula for the four-polytope $D$ gives $f_{14}=f_{04}+f_{24}-f_{34}$. Here $f_{24}=\sum_Tf_1(P/T)=B/2$ and $f_{34}=\sum_Rq_R=f_{35}$. We substitute this in $S/2-3f_{14}$ together with \eqref{e:S} and with $A=2(f_{03}+I-2f_3)$ from \eqref{e:eulerR}. All terms with $B$ and $f_{03}$ cancel and we get the stated identity.

By Lemma~\ref{l:UV} $3(f_{02}+f_{35})\le\frac32I+2256N$ and $\frac12X\le2178N$. Since $f_1\ge f_0$, the right side of the identity is at most $4434N$.
\end{proof}

\section{Dimension six: the cells}\label{s:cells}

For $e<H$ consider the three-polytope $L=H/e$. We call it a \emph{cell}. Its vertices, edges and facets are the faces $T$, $R$ and $D$ between $e$ and $H$. We regard the mark $\al$ as a mark on vertices of $L$ and the mark $\be$ as a mark on edges of $L$. By Section~\ref{s:marks} an edge marked $\be$ has no end marked $\al$. A vertex $T$ marked $\al$ is simple in $L$, that is, it has three neighbours, because $H/T$ is a facet of the tetrahedron $P/T$. We call the vertices without mark \emph{ordinary}.

In all counts over the cells, a face is counted once for each cell in which it occurs. We will show that all cells outside a set that supports $O(N)$ flags have a simple form: they arise from a tetrahedron by stacking vertices on some of its facets.

\subsection{Counting defects}\label{s:defects}

We define six kinds of defects and bound their numbers.

\smallskip\noindent\textit{Sides.}
Let $s$ be the total number of sides of all facets of cells that are not triangles. The facet $D$ of $H/e$ is the polygon $D/e$, and each $D$ lies in two $H$. Since $\ell\le4(\ell-3)$ for $\ell\ge4$, we have $s\le8E\le35520N$.

\smallskip\noindent\textit{Neighbours marked $\al$.}
Let $a$ be the number of edges of cells with both ends marked $\al$. For such an edge $R$ of $H/e$ the two polygons $T<R$ that contain $e$ are marked, and they are adjacent facets of $R$. By planarity a given $R$ has at most three times as many such $e$ as marked $T<R$. Since $q_R=3$, there are three $H>R$. So $a\le9\sum_{T\text{ marked}}d_T\le36f_2$.

\smallskip\noindent\textit{Deleted marks.}
The dual of Lemma~\ref{l:planar}, applied to the $R$ marked $\be$, says that the sum over all $T<H$ of $(\text{number of marked $R$ with }T<R<H)-1$, where positive, is at most $6\cdot4f_3$. If there is a marked $R>T$, then $p_T=3$, so the pair $(T,H)$ occurs in three cells $H/e$. So the sum of $(\text{number of edges marked $\be$ at the vertex})-1$, where positive, over all vertices of all cells is at most $72f_3$. As long as a vertex of a cell is on two edges marked $\be$, delete one of the two marks in this cell. Each deletion decreases the sum by at least one. So at most $72f_3$ marks are deleted. Let $g$ be their number. The edges themselves stay. After this the edges marked $\be$ form a matching in every cell.

\smallskip\noindent\textit{Unmatched vertices.}
Let $u$ be the number of ordinary vertices of cells that are on no edge with a remaining mark $\be$. The number of all vertices of cells is, by Euler's formula for $P/T$,
\[
 \sum_Tp_Tf_2(P/T)=\sum_Tp_T\Bigl(2-d_T+\tfrac12\sum_{R>T}q_R\Bigr)=2f_{02}-A+\tfrac12S .
\]
A polygon $T$ marked $\al$ occurs in $4p_T$ cells, so there are $4U$ vertices marked $\al$. An $R$ marked $\be$ is a tetrahedron with six edges and occurs in $6q_R$ cells. So $6V-g$ edges carry a remaining mark. They have $12V-2g$ different ends, all of them ordinary. By \eqref{e:S} and Lemma~\ref{l:UV}
\begin{align*}
 2f_{02}-A+\tfrac12S&=2f_{02}+\tfrac12A+\tfrac32B-\tfrac92I+\tfrac12X\\
 &\le\bigl(\tfrac12+2+6-\tfrac92\bigr)I+(752+1478+4434+2178)N=4I+8842N ,
\end{align*}
and therefore
\[
 u=2f_{02}-A+\tfrac12S-4U-12V+2g\le(8842+4\cdot5840+144)N=32346N .
\]

\smallskip\noindent\textit{Triangles without marks, and lonely vertices.}
A facet of a cell is \emph{retained} if it is a triangle and no two of its vertices are marked $\al$. A retained triangle has at most one vertex marked $\al$ and at most one edge with a remaining mark $\be$, since these edges form a matching. If it has both, the edge is opposite to the vertex. Let $y$ be the number of retained triangles with neither. A vertex marked $\al$ is on at most one retained triangle whose opposite edge has a remaining mark $\be$. Indeed the vertex has three neighbours, and any two edges among them share an end. Let $z$ be the number of vertices marked $\al$ for which there is no such triangle. So exactly $4U-z$ retained triangles have marks of both kinds.

To bound $y+z$ we count the marks on the retained triangles, that is, the incidences of a retained triangle with a vertex marked $\al$ on it or with an edge with a remaining mark on it. Each vertex marked $\al$ is on three facets, and each edge with a remaining mark is on two. This makes $12U+12V-2g$ incidences with all facets. On a facet with $\ell$ sides there are at most $\ell$ of them, since the edges with a remaining mark are disjoint and avoid the vertices marked $\al$. So at most $s$ are on facets with more than three sides. A triangle with two adjacent vertices marked $\al$ has at most three marks on it, and there are at most $2a$ such triangles. So at least $12U+12V-2g-s-6a$ incidences are with retained triangles.

On the other hand $y$ retained triangles have no mark on them, $4U-z$ have two, and the others have one. There are at most $2f_{14}$ retained triangles, since this is the number of all facets of cells. So the number of incidences is at most $2f_{14}-y+4U-z$. We get
\[
 y+z\le2f_{14}-8U-12V+2g+s+6a .
\]
By Lemmas~\ref{l:UV} and \ref{l:excess} this is at most
\[
 (7364+5\cdot5840+144+35520+216)N=72444N .
\]

\begin{lemma}\label{l:defects}
The total number $s+a+g+u+y+z$ of defects in all cells is at most $150000N$.
\end{lemma}
\begin{proof}
The sum of the bounds is $(35520+36+72+32346+72444)N=140418N$.
\end{proof}

\subsection{Cells with defects support few flags}\label{s:few}

Consider one cell $L$. Use the same letters $s,a,g,u,y,z$ for the numbers of defects in $L$, and let $b$ be their sum. Let $n$ be the number of vertices of $L$, and let $k$ be the number of vertices marked $\al$.

\begin{lemma}\label{l:size}
We have $n-k\le4+2b$ and $n\le12+8b$. If $b=0$, then $n-k=4$.
\end{lemma}
\begin{proof}
Let $\rho$ be the number of retained triangles and $m$ the number of edges with a remaining mark, so that $k+2m+u=n$. We count the incidences of marks with retained triangles as above. There are $3k+2m-l$ of them, where $l\ge0$ counts those on facets that are not retained, and $l=0$ if $b=0$. Since $k-z$ retained triangles have two marks on them and $y$ have none, this number is also $\rho-y+(k-z)$. So
\[
 \rho=2k+2m+y+z-l=n+k-u+y+z-l .
\]
Euler's formula gives $2n-4=\sum(\ell-2)$, where the sum is over the facets of $L$ and $\ell$ is the number of sides. A triangle contributes $1$ to this sum. The facets with more than three sides contribute at most $s$, and at most $2a$ triangles are not retained. So
\[
 2n-4\le\rho+s+2a\le n+k+y+z+s+2a ,
\]
which gives $n-k\le4+2b$. If $b=0$, then all facets are retained and $2n-4=\rho=n+k$.

There are at least $3k-2a$ edges between a vertex marked $\al$ and an ordinary vertex. They form a planar bipartite graph, so $3k-2b\le2n=2k+2(n-k)$. This gives $k\le2b+2(4+2b)=8+6b$ and $n\le12+8b$.
\end{proof}

We call the cell $L=H/e$ \emph{exact} if $b=0$. The three-polytope $L$ has $4f_1(L)\le12n$ complete flags. A complete flag of $P$ through $e$ and $H$ is a flag of $L$ with one of the two ends of $e$. So a cell with $b\ge1$ supports at most $24n\le24(12+8b)\le480b$ flags of $P$. By Lemma~\ref{l:defects}
\begin{equation}\label{e:bad}
 \text{at most }480\cdot150000N=7.2\cdot10^7N\text{ flags of $P$ pass through a cell $H/e$ that is not exact.}
\end{equation}

\subsection{The form of the exact cells}\label{s:exact}

Let $L$ be exact. There are no edges between vertices marked $\al$, all facets are triangles, there are four ordinary vertices, and the edges marked $\be$ match them in pairs. $L$ has $3n-6=3k+6$ edges, and $3k$ of them end at a vertex marked $\al$. So the other six edges join the four ordinary vertices, which form a complete graph $K_4$. This graph divides the sphere into four triangular regions. A vertex marked $\al$ lies in one of them, and its three neighbours are the three corners of the region. It divides the region into three triangles, none of which has all three corners. So a region contains at most one vertex marked $\al$. We have shown:
\begin{itemize}\setlength{\itemsep}{1pt}
\item[(i)] $L$ is combinatorially a tetrahedron with a new vertex stacked on some of its facets, at most one on each. The new vertices are exactly the vertices marked $\al$. The two edges marked $\be$ are opposite edges of the tetrahedron.
\item[(ii)] For each vertex marked $\al$ exactly one of the three triangles at it has an opposite edge marked $\be$. This holds because $z=0$.
\item[(iii)] $L$ has at most $8$ vertices, at most $18$ edges and at most $72$ complete flags.
\end{itemize}

Now fix $v<H$ and let $J=H/v$. This is a four-polytope, and its vertices, edges, polygons and facets are the $e$, $T$, $R$ and $D$ between $v$ and $H$. The figure of $J$ at a vertex $e$ is the cell $H/e$. The facet $D$ of $J$ is the three-polytope $Z=D/v$. In the polar polytope $P^\circ$ the faces corresponding to $D$ and $v$ are an edge $D^\circ$ and a facet $v^\circ$, and the cell $v^\circ/D^\circ$ of $P^\circ$ is polar to $Z$. We call $Z$ \emph{exact} if this cell of $P^\circ$ is exact. Polarity exchanges the marks. So (i) says the following for an exact $Z$.
\begin{itemize}\setlength{\itemsep}{1pt}
\item[(i$'$)] $Z$ is combinatorially a tetrahedron with some of its corners cut off. The new triangles are exactly the polygons marked $\be$. We call the other four polygons, which come from the facets of the tetrahedron, \emph{ordinary}. The six edges of the tetrahedron survive in shortened form, and two opposite ones carry the mark $\al$. No other edge of $Z$ is marked. Each ordinary polygon contains exactly one edge marked $\al$.
\end{itemize}
Indeed vertices stacked on facets of a tetrahedron leave its edges in place, and dually no edge is lost when the corners are cut. The four facets of the tetrahedron are paired by the matching, and the edge between two paired facets is marked. By \eqref{e:bad} for $P^\circ$, at most $7.2\cdot10^7N$ flags pass through a facet $D/v$ that is not exact.

We refer to the figures $H/e$ and the facets $D/v$ of $J$ both as cells of $J$. The marks are attached to the faces $T$ and $R$ of $P$. So different cells of $J$ see the same mark on the same face. In particular, whether a polygon of $J$ is ordinary does not depend on the exact facet in which we look at it.

\subsection{The local models do not fit together}\label{s:fit}

We work in $J=H/v$ and assume that all cells of $J$ that we use are exact. This leads to a contradiction. In Section~\ref{s:distance} we count how far we had to go.

\medskip\noindent\textit{The polygon test.}
Let $Y$ be an ordinary polygon of $J$, and let $Z_1$ and $Z_2$ be the two facets of $J$ that contain it. By (i$'$) it has a unique edge marked $\al$, the same in $Z_1$ and in $Z_2$. In $Z_1$ the polygon $Y$ is a triangle with $t$ corners cut off, so it has $3+t$ sides, and the same holds in $Z_2$ with the same $t$. We call the $t$ sides that arise by cutting \emph{new in $Z_1$}, and similarly for $Z_2$. No two sides that are new in $Z_1$ are adjacent, and none of them is marked $\al$.

No side of $Y$ is new both in $Z_1$ and in $Z_2$. To see this, let $T$ be a side that is new in $Z_1$. Then $T$ lies in a polygon $R'$ of $Z_1$ that is marked $\be$. So $T$ is not marked $\al$. Let $e$ be an end of $T$. In the exact cell $H/e$ the vertex $T$ is ordinary, so it is on exactly one edge marked $\be$. So $R'$ is the only polygon of $J$ that contains $T$ and is marked $\be$. If $T$ were also new in $Z_2$, then $R'$ would lie in $Z_1\cap Z_2=Y$ and would be equal to $Y$. But $Y$ is not marked.

So $Y$ has $2t$ different new sides apart from the side marked $\al$. Hence $2t\le2+t$ and $t\le2$. Moreover:
\begin{equation}\label{e:test}
\parbox{.86\linewidth}{\itshape in neither of the two facets are both ends of the edge marked $\al$ on $Y$ cut off.}
\end{equation}
Suppose that both are cut off in $Z_1$. Then $t=2$, $Y$ is a pentagon, and the new sides of $Z_1$ are the two neighbours of the side marked $\al$. The two sides new in $Z_2$ must be the remaining two sides, but these are adjacent. This is impossible.

\begin{center}
\begin{tikzpicture}[scale=1,line join=round,every node/.style={font=\small}]
 \begin{scope}
  \coordinate (A) at (0,0); \coordinate (B) at (3.1,-.35); \coordinate (C) at (4.1,.95); \coordinate (O) at (1.9,2.9);
  \coordinate (a1) at (barycentric cs:A=.73,B=.27); \coordinate (a2) at (barycentric cs:A=.73,C=.27); \coordinate (a3) at (barycentric cs:A=.73,O=.27);
  \coordinate (c1) at (barycentric cs:C=.73,B=.27); \coordinate (c2) at (barycentric cs:C=.73,A=.27); \coordinate (c3) at (barycentric cs:C=.73,O=.27);
  \draw[densely dotted] (a1)--(A)--(a3) (c1)--(C)--(c3);
  \draw[dashed] (a2)--(c2) (a1)--(a2)--(a3) (c1)--(c2)--(c3);
  \draw[line width=.6pt] (a1)--(B)--(O)--(a3)--cycle (B)--(c1)--(c3)--(O);
  \draw[line width=2pt] (a1)--(B); \draw[line width=2pt] (O)--(c3);
  \node[below] at (barycentric cs:a1=.5,B=.5) {$\alpha$}; \node[above right] at (barycentric cs:O=.5,c3=.5) {$\alpha$};
  \node at (.42,.34) {$\beta$}; \node at (3.79,.95) {$\beta$};
 \end{scope}
 \begin{scope}[xshift=8.1cm,yshift=1.25cm]
  \foreach \i in {0,...,4} \coordinate (p\i) at ({126-72*\i}:1.35);
  \draw[line width=.6pt] (p0)--(p1)--(p2)--(p3)--(p4)--cycle;
  \draw[line width=2pt] (p0)--(p1);
  \draw[line width=1.1pt,dash pattern=on 4pt off 2pt] (p1)--(p2) (p4)--(p0);
  \node[above] at (barycentric cs:p0=.5,p1=.5) {$\alpha$};
  \node[right] at (barycentric cs:p1=.5,p2=.5) {\,new in $Z_1$}; \node[left] at (barycentric cs:p4=.5,p0=.5) {new in $Z_1$\,};
 \end{scope}
\end{tikzpicture}

\smallskip
\begin{minipage}{.9\linewidth}\small Left: an exact facet $Z$ with two corners cut off, one at each edge marked $\al$. Right: the pentagon that is excluded in \eqref{e:test}. The two lower sides are adjacent, so they cannot both be new in $Z_2$.\end{minipage}
\end{center}

\medskip\noindent\textit{The endpoint test.}
Let $T$ be an edge of $J$ marked $\al$. Since $H/T$ is a triangle, $T$ lies in exactly three facets of $J$ and in three polygons of $J$, one for each pair of these facets. The polygons are ordinary, because no marked $R$ contains a marked $T$. Let $e$ be an end of $T$. In the exact cell $H/e$ the vertex $T$ is simple, and the three triangles at it are the three facets $D$ of $J$ at $T$. In the triangle of $D$ the side opposite to $T$ is the third polygon $R''$ of $D$ at $e$, next to the two polygons that contain $T$. By (i$'$) the polygon $R''$ is marked $\be$ exactly if the corner of $D/v$ at the end $e$ of $T$ has been cut off. By (ii) this happens for exactly one of the three facets. So
\begin{equation}\label{e:end}
\parbox{.86\linewidth}{\itshape at each end of $T$ exactly one of the three facets at $T$ has its corner cut off.}
\end{equation}

\medskip\noindent\textit{The contradiction.}
Let $T_0$ be an edge of $J$ marked $\al$. By \eqref{e:end} each end of $T_0$ determines one of the three facets at $T_0$, the one in which this end is cut off. By \eqref{e:test} the two ends determine different facets. Let $Z$ be the third facet at $T_0$. In $Z$ neither end of $T_0$ is cut off.

Let $Y$ be one of the two polygons of $Z$ that contain $T_0$. It is ordinary. The other facet $Z'$ that contains $Y$ is one of the three facets at $T_0$, so one end of $T_0$ is cut off in it. Hence $Y$ is not a triangle. In $Z$ the polygon $Y$ comes from a face of a tetrahedron, that is, from a triangle with corners cut off. The corners at the two ends of $T_0$ are not cut off. So its third corner is.

Let $T_1$ be the other edge of $Z$ marked $\al$. It is opposite to $T_0$ in the tetrahedron. The two faces of the tetrahedron that contain $T_0$ have the two ends of $T_1$ as their third corners. So both ends of $T_1$ are cut off in $Z$. This contradicts \eqref{e:test} for an ordinary polygon of $Z$ that contains $T_1$.

\subsection{The distance to a cell that is not exact}\label{s:distance}

Fix $v<H$ and $J=H/v$. A complete flag of $P$ through $v$ and $H$ is a complete flag of $J$. We say that a flag is \emph{in} the cell $H/e$ or $D/v$ if it contains $e$ or $D$. A \emph{move across a cell} replaces a flag in the cell by another flag in the same cell. So a move across $H/e$ keeps $v,e,H$ and a move across $D/v$ keeps $v,D,H$. By (iii) and its dual an exact cell contains at most $72$ flags.

Start with any flag $\varphi$ in $J$, and suppose that all cells of $J$ that can be reached from $\varphi$ by at most four moves across exact cells are exact. Let $Z_0=D/v$ be the facet of $\varphi$. By (i$'$) it has an edge $T_0$ marked $\al$. The following cells can be reached. In each line we use that we can move within a facet to any of its vertices and within the figure of a vertex to any facet at this vertex.
\begin{center}\small
\begin{tabular}{@{}cl@{}}
\toprule
moves & cells that contain the new flag\\
\midrule
$0$ & the facet $Z_0$\\
$1$ & the figures at the ends of $T_0$\\
$2$ & all three facets at $T_0$\\
$3$ & the figures at all vertices of these three facets\\
$4$ & all facets at the marked edges of these three facets\\
\bottomrule
\end{tabular}
\end{center}
The proof in Section~\ref{s:fit} uses only cells in this list. The endpoint test is applied to $T_0$ and needs the three facets at $T_0$ and the figures at its ends. The polygon test is applied to polygons that contain $T_0$ and to one polygon of $Z$ that contains $T_1$. It needs the two facets that contain the polygon and the figures at vertices of the polygon. All these polygons lie in a facet at $T_0$, so their vertices are vertices of the three facets at $T_0$. The second facet at the polygon that contains $T_1$ is a facet at $T_1$. So we get a contradiction.

Hence from every flag $\varphi$ we can reach a flag in a cell that is not exact, by at most four moves across exact cells: take a cell that is not exact and for which the number of moves is as small as possible. Now count backwards. By \eqref{e:bad} and its dual, at most $1.44\cdot10^8N$ flags are in a cell that is not exact. A given flag is in one figure $H/e$ and in one facet $D/v$. So there are at most $2\cdot72=144$ flags from which it can be reached by one move across an exact cell. Therefore
\[
 F(P)\le1.44\cdot10^8N\sum_{j=0}^4144^j=62\,350\,352\,784\,000\,000\,N(P)<10^{17}N(P).
\]
This proves Theorem~\ref{t:six}.\hfill$\square$

\section{Dimension seven}\label{s:seven}

\begin{proof}[Proof of Theorem~\ref{t:seven}]
Let $P$ be a seven-polytope. Every pair of a polygon and a three-dimensional face containing it extends to a complete flag, and different pairs give different flags. So $f_{23}\le F$. For the other bound, choose first an edge $e$ and one of its two ends. Then use Theorem~\ref{t:five} for the five-polytope $P/e$, whose polygons are the faces of dimension four that contain $e$. Then use $f_2(P/e)\le4f_1(P/e)$ from Theorem~\ref{t:polygons}, where the edges of $P/e$ are the three-dimensional faces that contain $e$. Finally a three-dimensional face has at most three times as many edges as polygons. This gives
\[
 F=2\sum_eF(P/e)\le864f_{14}\le3456f_{13}\le10368f_{23}.
\]

For $f_{23}=O(N^{4/3})$ we argue as Bondarenko and Poliakova do in dimension five. A face $X$ satisfies $X=P\cap\aff X$. So different faces have different affine hulls, and $T<R$ holds if and only if $\aff T\subset\aff R$. So $f_{23}$ counts incidences between at most $N$ planes and three-dimensional flats in $\R^7$. The number of incidences between $n$ flats of dimension $k$ and $n$ flats of dimension $k+1$ is $O(n^{4/3})$ \cite[Theorem~1 and Lemma~4]{kssy}. This follows from the Szemer\'edi--Trotter theorem: a generic affine subspace of codimension two meets the flats in distinct points and lines, and a generic projection to a plane keeps them distinct and keeps the incidences.
\end{proof}

The step from faces to flats cannot give a linear bound by itself, since the Szemer\'edi--Trotter bound is sharp for general points and lines. It forgets that all the flats come from one polytope.

\section{A bound by one middle face number}\label{s:single}

We prove Theorem~\ref{t:single}. From here on we use ranks: the rank of a face is its dimension plus one, and the empty face has rank zero. A complete flag of $P$ is the same as a maximal chain $\varnothing=C_0<C_1<\dots<C_r=P$ with $C_i$ of rank $i$. Let $C$ be a uniformly random maximal chain. All logarithms are natural, and $\Hh$ denotes Shannon entropy. For $i\le j$ let $W(i,j)$ be the expected logarithm of the number of maximal chains of the interval $[C_i,C_j]$. So $W(0,r)=\log F$. For given $C_i$ and $C_j$ the part of $C$ between them is uniformly distributed and independent of the rest. So for $i\le k\le j$
\begin{equation}\label{e:W}
 \Hh(C_k\mid C_i,C_j)=W(i,j)-W(i,k)-W(k,j).
\end{equation}

\emph{Flips.} For $0<i<r$ there are exactly two faces of rank $i$ between $C_{i-1}$ and $C_{i+1}$. Replacing $C_i$ by the other one is a bijection on the maximal chains. So the new chain is again uniformly distributed. We use flips in the following way. Flip at the ranks $i-1,i-2,\dots,1$ in this order. This changes $C_{i-1},\dots,C_1$ into $C'_{i-1},\dots,C'_1$, and
\begin{equation}\label{e:flip}
 C'_j\not\le C_{i-1}\qquad\text{for }1\le j\le i-1 .
\end{equation}
This is clear for $j=i-1$. If $C'_j\le C_{i-1}$ for a smaller $j$, then also $C'_{j+1}=C'_j\vee C_j\le C_{i-1}$, and we get a contradiction by induction. So $C'_1$ is a vertex of $C_i$ that does not lie in $C_{i-1}$, and it has the same distribution as $C_1$.

\begin{lemma}\label{l:sign}
Let $Q$ be a polytope of rank $n\ge2$, and let $p_v$ be the probability that a uniformly random complete flag of $Q$ contains the vertex $v$. Let $\Hh(p)$ be the entropy of this distribution. Then
\[
 \log F(Q)\le\tfrac12(n-1)\Hh(p)+\log(n!)+1 .
\]
\end{lemma}
\begin{proof}
Identify each vertex with its lift to homogeneous coordinates in $\R^n$. Order the vertices by decreasing $p_v$, with ties broken in a fixed way. In each face of rank $i$ choose a basis of $i$ vertices greedily in this order. For a complete flag $C$ and $1\le i\le n$ let $s_i$ be the first member of the basis of $C_i$ that does not lie in $C_{i-1}$. Then $s_1,\dots,s_n$ is a basis of $\R^n$ and $s_1,\dots,s_{i}$ span the span of $C_i$. Record the position of $s_i$ in the basis of $C_i$. The string of these positions has at most $n!$ values.

The vertex $s_i$ comes first among all vertices of $C_i$ outside $C_{i-1}$. Indeed, the members of the basis before $s_i$ lie in $C_{i-1}$. A vertex $w$ of $C_i$ before $s_i$ in the order that is not in the basis was rejected because it is in the span of these. So it is in $C_i\cap\Span C_{i-1}=C_{i-1}$. By \eqref{e:flip} there is a vertex of $C_i$ outside $C_{i-1}$ with the distribution $p$. Therefore, also for $i=1$,
\begin{equation}\label{e:EH}
 \EE[-\log p_{s_i}]\le\Hh(p).
\end{equation}

Fix a generic vector $x\in\R^n$. For a flag write $x=\sum c_is_i$. All $c_i$ are nonzero. Let $U_+$ be the set of $s_i$ with $i\le n-1$ and $c_i>0$, and $U_-$ the set of $s_i$ with $i\le n-1$ and $c_i<0$. We claim that $U_+$ and the string determine the flag, and that $U_-$ and the string determine it too. Let $C\ne C'$ be flags with the same string, and let $j-1$ be the highest rank at which they differ. Then $s_i=s'_i$ for $i\ge j$. Project $x$ along the span of $s_{j+1},\dots,s_n$ to the span of $C_j=C'_j$. The result $x_j$ is the same for both flags, and $x_j=\sum_{i\le j}c_is_i=\sum_{i\le j}c'_is'_i$. Let $\lambda$ be the linear form on the span of $C_j$ that vanishes on the facet $C_{j-1}$ and satisfies $\lambda(s_j)=1$. It is nonnegative on $C_j$. Define $\lambda'$ in the same way for $C'_{j-1}$. Then $\lambda(x_j)=c_j$ and $\lambda'(x_j)=c'_j$. These are different, since $\lambda\ne\lambda'$ and $x$ is generic. By symmetry let $c_j<c'_j$. Then
\[
 0<(\lambda'-\lambda)(x_j)=\sum_{i<j}c_i\lambda'(s_i)=-\sum_{i<j}c'_i\lambda(s'_i),
\]
because $\lambda'-\lambda$ vanishes at $s_j=s_j'$. So there is an $i<j$ with $c_i>0$ and $\lambda'(s_i)>0$. This $s_i$ is in $U_+$ for $C$. It is not in $C'_{j-1}$, so it is none of $s'_1,\dots,s'_{j-1}$, and it is none of $s_j,\dots,s_n$. So it is not in $U_+$ for $C'$. In the same way there is an $i<j$ with $c'_i<0$ and $\lambda(s'_i)>0$, and $s'_i$ is in $U_-$ for $C'$ but not for $C$. This proves the claim.

For sets $U$ of vertices, $\sum_U\prod_{v\in U}p_v=\prod_v(1+p_v)\le e$. So by Gibbs' inequality a random set $U$ has entropy at most $1+\EE\sum_{v\in U}(-\log p_v)$. By the claim $\log F(Q)\le\log(n!)+1+\EE\sum_{v\in U_+}(-\log p_v)$, and the same holds for $U_-$. Add the two bounds, use \eqref{e:EH} for $i\le n-1$, and divide by two.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:single}]
Put $L_k=W(0,k)$ and $c=\log(4\,r!)$. Let $3\le k\le r$. Apply Lemma~\ref{l:sign} to the polar of each face of rank $k$. The distribution of the vertex becomes the distribution of $C_{k-1}$ for given $C_k$, and by \eqref{e:W} its mean entropy is $L_k-L_{k-1}$. So
\[
 L_k\le\tfrac12(k-1)(L_k-L_{k-1})+\log(k!)+1 .
\]
Since $\log(k!)+1\le c$, this gives $(k-1)(L_{k-1}-c)\le(k-3)(L_k-c)$. With $a_k=(k-1)(k-2)$ we get by iteration, for $2\le x\le r$,
\[
 L_x-c\le\frac{a_x}{a_r}(\log F-c).
\]
The same argument for the polar polytope gives $W(x,r)-c\le\frac{a_{r-x}}{a_r}(\log F-c)$ for $x\le r-2$. By \eqref{e:W} with $i=0$, $j=r$ and $k=x$ we have $\log f_{x-1}\ge\Hh(C_x)=\log F-L_x-W(x,r)$. Now $a_r=a$ and $a_r-a_x-a_{r-x}=2x(r-x)-2=D$. So
\[
 a\log f_{x-1}\ge a\log F-2ac-(a-D)(\log F-c)=D\log F-(a+D)c .
\]
This is the first assertion. For $x=\lfloor r/2\rfloor$ we have $x(r-x)=\lfloor r^2/4\rfloor$. If $r=d+1$ is even, $a/D=2(r-1)(r-2)/(r^2-4)=2-6/(r+2)$. If $r$ is odd, $a/D=2(r-1)(r-2)/(r^2-5)=2-(6r-14)/(r^2-5)$.
\end{proof}

\section{A bound for lattices}\label{s:lattice}

We prove Theorem~\ref{t:lattice}. Let $\Lambda$ be as in the theorem, with least element $C_0$ and greatest element $C_r$. We keep the notation of Section~\ref{s:single} for a uniformly random maximal chain $C$ of $\Lambda$, and we write $F$ for the number of maximal chains. The properties \eqref{e:W} and \eqref{e:flip} hold as before, with the same proofs, and so do their duals and their versions for intervals. Every interval of $\Lambda$ has the property in the theorem, too. Put
\[
 A(i,j)=W(i,j)-\log((j-i)!).
\]

\begin{lemma}[{\cite[Proposition~C]{bp}}]\label{l:step}
Let $[a,b]$ be an interval of rank $s\ge1$ and let $w_v>0$ be weights on its atoms. For a coatom $J$ let $Z_J$ be the sum of $w_v$ over all atoms $v\not\le J$. Let $V$ and $J_0$ be the atom and the coatom of a uniformly random maximal chain of $[a,b]$. Then
\[
 \EE\log Z_{J_0}\ge\EE\log w_V+\Hh(V)-\log s .
\]
\end{lemma}
\begin{proof}
For $s=1$ we have $V=b$ and $J_0=a$, and both sides are equal. Let $s\ge2$. By \eqref{e:flip}, for each chain with coatom $J_0$ the flips give an atom $V'\not\le J_0$ with the same distribution as $V$. The dual shows that for every atom $v$ there is a coatom $J\not\ge v$. So $c_v=\min_{J\not\ge v}Z_J$ is defined, and $\EE\log Z_{J_0}\ge\EE\log c_{V'}=\EE\log c_V$.

We claim $\sum_vw_v/c_v\le s$. Start with $G=b$. While $G\ne a$, choose a coatom $J\not\ge G$ with the smallest $Z_J$. Every coatom that misses an atom $v\le G$ does not contain $G$. So $c_v=Z_J$ for all atoms $v\le G$ with $v\not\le J$, and these $v$ contribute at most one to the sum. Replace $G$ by $G\wedge J$, which has smaller rank. After at most $s$ steps $G=a$ and all atoms have been counted. This proves the claim. With $p_v$ the probability of $V=v$, Jensen's inequality gives
\[
 \EE\log\frac{w_V}{c_Vp_V}\le\log\sum_v\frac{w_v}{c_v}\le\log s . \qedhere
\]
\end{proof}

For $0\le i\le x\le j\le r$ put $k=i+j-x$, and let $Z(i,x,j)$ be the sum of the probabilities $\Pr(C_k=Y)$ over all $Y$ of rank $k$ with
\[
 Y\wedge C_x=C_i\quad\text{and}\quad Y\vee C_x=C_j .
\]
In the sum $Y$ runs over $\Lambda$, and $C_i,C_x,C_j$ come from the random chain. Put $z(i,x,j)=\EE\log Z(i,x,j)$.

\begin{lemma}\label{l:moves}
All $Z(i,x,j)$ are positive. For $x<j$
\[
 z(i,x,j)\ge z(i+1,x+1,j)+A(i,x+1)-A(i+1,x+1),
\]
and for $i<x$
\[
 z(i,x,j)\ge z(i,x-1,j-1)+A(x-1,j)-A(x-1,j-1).
\]
\end{lemma}
\begin{proof}
If $x=j$, then $k=i$ and $Y=C_i$ is the only solution. It has positive probability. Let $x<j$. Let $u$ be an atom of $[C_i,C_{x+1}]$ with $u\not\le C_x$. Then $u\wedge C_x=C_i$ and $u\vee C_x=C_{x+1}$. Replace the part of the chain between $C_i$ and $C_{x+1}$ by a chain through $u$. If $Y$ is a solution for the new chain and $(i+1,x+1,j)$, so that $Y\wedge C_{x+1}=u$ and $Y\vee C_{x+1}=C_j$, then $Y\wedge C_x=u\wedge C_x=C_i$. Also $Y\vee C_x\ge u\vee C_x=C_{x+1}$, so $Y\vee C_x=C_j$. The rank of $Y$ is the same number $k$. So $Y$ is a solution for the old chain and $(i,x,j)$. Different $u$ give different $Y$, since $u=Y\wedge C_{x+1}$. Let $w_u$ be the value of $Z(i+1,x+1,j)$ for the new chain. It depends only on $u$, $C_{x+1}$ and $C_j$. By induction on $j-x$ it is positive, and we have shown that $Z(i,x,j)\ge\sum_{u\not\le C_x}w_u$. Such $u$ exist by \eqref{e:flip}. So $Z(i,x,j)>0$.

Given the chain outside the interval $[C_i,C_{x+1}]$, its part inside is uniformly distributed, with atom $C_{i+1}$ and coatom $C_x$. Lemma~\ref{l:step} for this interval, averaged over the outside part, gives
\[
 z(i,x,j)\ge z(i+1,x+1,j)+\Hh(C_{i+1}\mid C_i,C_{x+1})-\log(x+1-i).
\]
By \eqref{e:W} this is the first inequality. The second is the first one for the opposite lattice.
\end{proof}

\begin{lemma}\label{l:cut}
Let $i<x<j$ with $x-i=j-x$. Then
\[
 \Hh(C_i\mid C_0,C_x)+\Hh(C_j\mid C_x,C_r)+A(i,x+1)+A(x,j)\le\Hh(C_x).
\]
\end{lemma}
\begin{proof}
Apply the two inequalities of Lemma~\ref{l:moves} alternately, starting with the first. One pair of steps goes from $(i,x,j)$ to $(i+1,x,j-1)$ and gains
\[
 A(i,x+1)-A(i+1,x+1)+A(x,j)-A(x,j-1).
\]
After $x-i$ pairs we reach $(x,x,x)$. The gains add up to $A(i,x+1)+A(x,j)$, because $A(x,x+1)=A(x,x)=0$. For $(x,x,x)$ the only solution is $Y=C_x$, so $z(x,x,x)=-\Hh(C_x)$. Hence $z(i,x,j)\ge-\Hh(C_x)+A(i,x+1)+A(x,j)$.

On the other hand fix $C_x$. For different pairs $(C_i,C_j)$ the sets of solutions $Y$ are disjoint, so the values $Z$ of all pairs add up to at most $1$. For given $C_x$ the faces $C_i$ and $C_j$ are independent, so the pair has entropy $\eta=\Hh(C_i\mid C_x)+\Hh(C_j\mid C_x)$ on average. By Gibbs' inequality $z(i,x,j)\le-\eta$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:lattice}]
Let $x=\lfloor r/2\rfloor$ and use Lemma~\ref{l:cut} with $i=0$ and $j=2x$. By \eqref{e:W} we have $\Hh(C_{2x}\mid C_x,C_r)+W(x,2x)=W(x,r)$, since $r-2x\le1$ and so $W(2x,r)=0$. Put $\Lambda_0=\log|\Lambda|$. Then
\begin{equation}\label{e:extra}
 W(0,x+1)+W(x,r)\le\Lambda_0+\log((x+1)!\,x!)\le\Lambda_0+\log(r!),
\end{equation}
where the last step uses $\binom{2x}x\ge x+1$. Also \eqref{e:W} gives
\begin{equation}\label{e:middle}
 \log F-\Lambda_0\le\log F-\Hh(C_x)=W(0,x)+W(x,r).
\end{equation}

Put $S_i=W(0,i)+W(r-i,r)$. We claim that $S_{i+1}-S_i$ is nondecreasing in $i$. By symmetry it is enough to show this for $L_i=W(0,i)$. By \eqref{e:W} $L_i-L_{i-1}=\Hh(C_{i-1}\mid C_i)$. Flip the chain at rank $i$ to get $C'_i$. Then $C_{i-1}=C_i\wedge C'_i$. Since $C_{i-1}$ and $C_{i+1}$ are independent for given $C_i$,
\[
 \Hh(C_{i-1}\mid C_i)=\Hh(C_{i-1}\mid C_i,C_{i+1})\le\Hh(C'_i\mid C_i,C_{i+1})\le\Hh(C'_i\mid C_{i+1})=\Hh(C_i\mid C_{i+1}).
\]
The last expression is $L_{i+1}-L_i$. This proves the claim. We also have $S_2=2\log2$.

Let $\theta=S_{x+1}-S_x$. Add \eqref{e:middle} to its version for the opposite lattice, and do the same with \eqref{e:extra}. This gives
\[
 2\log F-2\Lambda_0\le S_x+S_{r-x},\qquad S_{x+1}+S_{r-x}\le2\Lambda_0+2\log(r!).
\]
So $\theta\le4\Lambda_0+2\log(r!)-2\log F$. Here $r-x$ is $x$ or $x+1$. By the claim $S_x\le2\log2+(x-2)\theta$, and in both cases $S_x+S_{r-x}\le4\log2+(r-4)\theta$. Hence
\[
 2\log F-2\Lambda_0\le4\log2+(r-4)\bigl(4\Lambda_0+2\log(r!)-2\log F\bigr).
\]
Collecting terms and using $2\log2\le\log(r!)$ we get $(r-3)\log F\le(2r-7)\Lambda_0+(r-3)\log(r!)$. Since $\frac{2r-7}{r-3}=2-\frac1{r-3}$, this is the assertion.
\end{proof}

\section{What has been checked, and what is open}\label{s:scope}

\textbf{Lean.} The Lean~4 files that accompany this paper prove the following statements, from the standard axioms of Lean and Mathlib only. A polytope is the convex hull of a finite set of points in a real normed space of finite dimension, and its faces are its nonempty convex extreme subsets.
\begin{itemize}\setlength{\itemsep}{1pt}
\item \texttt{Barany.five\_intrinsic} and \texttt{Barany.five\_sharp} give $F\le432f_2$ and $F<204N$ for every five-polytope (Theorem~\ref{t:five}). A sweep with a linear function gives the planar bounds $3v$ and $2v$. In each three-dimensional figure Euler's formula and the minimum face size give $3v-6$ for the full graph.
\item \texttt{Barany.single\_rank\_intrinsic} and \texttt{Barany.sign\_power}: Theorem~\ref{t:single}, for each $x$, and for $x=\lfloor r/2\rfloor$ with $f_{x-1}$ replaced by $N$.
\item \texttt{Wider.power}: Theorem~\ref{t:lattice}. \texttt{Barany.subquadratic}: its consequence for a $d$-polytope in a $d$-dimensional space, $F^{d-2}\le((d+1)!)^{d-2}(N+1)^{2d-5}$.
\end{itemize}
The manifold corollary in Section~\ref{s:five} and Theorem~\ref{t:seven} are outside this verification.

\smallskip\textbf{The missing step.} The inequality $f_2\le4f_1$ for every real five-polytope is proved on paper in Section~\ref{s:polygons} and Appendix~\ref{s:elementary}. It remains an assumption in the general Lean proof in dimension six. For a chosen family of polygons, \texttt{SixFlags.subset\_intrinsic} deduces Theorem~\ref{t:polygons} from the cubic coefficient equations in the proof of Lemma~\ref{l:inject}. Lean counts only the edges of the chosen polygons and cancels their diagonals. Existence of the coefficients is not verified.

Here is how the two formulations of the missing step agree. Lift each generator $p_i$ of a finite hull to $(p_i,1)$. The generators on a face recover it by convex hull. On their linear span the map $(x,t)\mapsto x-tp_i$, with $p_i$ any generator on the face, has image the direction space of that face and kernel the line through $(p_i,1)$. Thus each nonempty face has rank one greater than its affine dimension. Conversely, for vectors $v_i$ of height $h(v_i)=1$, choose linear coordinates $A$. The maps $v\mapsto(Av,h(v))$ and $(x,t)\mapsto A^{-1}x$ take the two configurations into one another. They preserve exposed index sets and their ranks. This proves the equivalence even in a larger ambient space (\texttt{SixFlags.Cubic.configuration\_iff}).

\smallskip\textbf{Dimension six.} Put $C=10^{17}$. The formal count uses four moves as in Section~\ref{s:distance}. At a marked edge the test uses the figures at its two ends and the facets through that edge. There is no need to inspect every vertex of each new facet.
\begin{itemize}\setlength{\itemsep}{1pt}
\item \texttt{SixFlags.six\_of\_configuration} and \texttt{SixFlags.six\_of\_five\_polygons} give $F\le C N$ assuming the homogeneous and ordinary versions of $f_2\le4f_1$, respectively.
\item \texttt{SixFlags.six\_residual} gives $F\le C B$ for every real six-polytope, where
\[B=\max\bigl(N,\ f_2+\lceil[f_{03}-4f_{02}]_+/6\rceil,\ f_3+\lceil[f_{25}-4f_{35}]_+/6\rceil\bigr).\]
By Theorem~\ref{t:polygons} applied to vertex figures and dually, $B=N$.
\item \texttt{SixFlags.six\_intrinsic} gives $F\le144f_{23}$ without any extra hypothesis.
\end{itemize}
For an example where the two incidence estimates can be checked directly, suppose each edge lies in at most $13$ polygons and each four-face has at most $13$ facets. Every vertex in the five-dimensional figures under consideration has degree $d_v\le13$. Each polygon through it determines two incident edges, whose join recovers the polygon. Hence $3f_2\le\sum_v\binom{d_v}{2}\le6\sum_v d_v=12f_1$. This gives $F\le C N$ in this case (\texttt{SixFlags.six\_of\_local\_degrees}).

\smallskip\textbf{Programs.} Small exact programs test the identities and inequalities of Sections~\ref{s:five}, \ref{s:count} and \ref{s:seven} on $46$ polytopes of dimension five to seven, the degree test on two further examples with maximum degrees $13$ and $14$, Lemma~\ref{l:inject} by computing ranks for $15$ five-polytopes, the finite combinatorics and the constants of Section~\ref{s:cells}, and Lemmas~\ref{l:degree}, \ref{l:matrix} and \ref{l:positive} on the $140$ vertex links of $12$ five-polytopes. They are tests of the text and not part of the proofs.

\smallskip\textbf{Open.} We do not know whether \eqref{e:question} holds in any dimension $d\ge7$. For $d=7$ it would be enough to bound $f_{23}$ by a constant times $N$. The argument for dimension six starts from the inequality $f_{03}\le4f_{02}$, which compares two counts that already contain a vertex. We have no replacement for it in dimension seven.

\smallskip\textbf{Revisions.} Version 2 lowered the constant in Theorem~\ref{t:six} from $10^{21}$ to $10^{17}$ and added Appendix~\ref{s:elementary}. Version 3 completes the Lean proof of Theorem~\ref{t:five} and recovers $10^{17}$ in the conditional proof of Theorem~\ref{t:six}.

\section*{Contributions and use of AI}

The mathematics was found and written by AI systems run by Mack Grenfell. GPT-6.3 Astra, working in Codex, found the theorems and their proofs, including the shorter count and the argument of Appendix~\ref{s:elementary}, wrote the first drafts and wrote the Lean files. Claude Opus 5.6 merged the drafts into this paper, derived the proofs again line by line, worked out the explicit constant in dimension six and wrote the test programs. In version 2 it also reduced the number of moves in Section~\ref{s:distance} from five to four, and it rebuilt the Lean files and checked that the formal statements say what this paper says. A separate session of Claude Opus 5.6 read version 1 of the proof in dimension six and found no gap. For version 3 Codex extended the Lean proofs, revised the verification notes and ran the checks, including a separate AI review. No person has checked the proofs. The paper has not been peer reviewed.

\appendix
\section{Theorem 3 without the hard Lefschetz theorem}\label{s:elementary}

We prove \eqref{e:B3} from first principles, for a suitable triangulation of the polygons of $Q$. The rest of the proof of Theorem~\ref{t:polygons} is in Section~3.3, which works for every triangulation of the polygons by diagonals. Most ingredients are known: the localization formula for the degree, the volume polynomial, and the argument of Alexandrov for the signature of mixed volumes. In effect we prove the few cases of the Hodge--Riemann relations that are needed. We give all details, since the fans here have more rays than the polytopes for which these facts are usually stated.

\subsection{The degree}\label{s:degree}

Let $\Sigma$ be a complete simplicial fan in $V=\R^m$ that is the normal fan of a simple polytope $K'\subset V^*$. Choose a vector $a_i\ne0$ on each ray. Let $x_i$ be the function that is linear on the cones of $\Sigma$ with $x_i(a_j)=\delta_{ij}$. Let $R$ be the ring of continuous functions that are polynomial on each cone. As in the proof of Lemma~\ref{l:local}, the monomials in the $x_i$ whose support spans a cone are a basis of $R$. Let $S=\Sym(V^*)$ and $A=R/S_+R$. Put $b_j=\dim A_j$. Linear forms on $V$ are determined by their values on the rays, so $b_1$ is the number of rays minus $m$.

For a cone $\sigma$ of dimension $m$ let $f^\sigma$ be the polynomial on $V$ that agrees with $f\in R$ on $\sigma$, and let $d_\sigma>0$ be the absolute value of the determinant of the vectors $a_i$, $i\in\sigma$. Put
\[
 L(f)=\sum_\sigma\frac{f^\sigma}{d_\sigma\prod_{i\in\sigma}x_i^\sigma}.
\]

\begin{alemma}\label{l:degree}
\textup{(a)} $L(f)$ is a polynomial. So $L$ is an $S$-linear map $R\to S$ that lowers degrees by $m$, and it induces a linear map $\deg:A_m\to\R$.
\textup{(b)} The pairing $A_j\times A_{m-j}\to\R$, $(f,g)\mapsto\deg(fg)$, is perfect for $0\le j\le m$.
\textup{(c)} Let $m=2$ or $m=4$. The symmetric form $\deg(fg)$ on $A_{m/2}$ has exactly $b_1-1$ negative squares.
\end{alemma}
\begin{proof}
(a) The poles are simple and lie on hyperplanes spanned by walls. Let the wall $\tau$ lie between $\sigma=\tau+a$ and $\sigma'=\tau+a'$. Up to sign $d_\sigma x_a^\sigma(y)$ is the determinant of $y$ and the vectors of $\tau$, and $d_{\sigma'}x_{a'}^{\sigma'}(y)$ is its negative. The other coordinates and $f$ agree on the span of $\tau$. So in the sum of the two terms the pole along this hyperplane cancels. The terms with a pole on a given hyperplane come in such pairs. So $L(f)$ is a polynomial. In degree $m$ the map $L$ vanishes on $S_+R$, since it is $S$-linear and zero in degrees below $m$.

(b) The cones $\sigma$ correspond to the vertices $p_\sigma$ of $K'$. Choose a generic $z\in V$ and order the cones by increasing $p_\sigma(z)$. If $\sigma'$ is the neighbour of $\sigma$ across the wall that omits $a_i$, then $p_\sigma-p_{\sigma'}$ is a positive multiple of $x_i^\sigma$. So $\sigma'$ is earlier than $\sigma$ if and only if $i$ is in $D_\sigma=\{i\in\sigma:x_i^\sigma(z)>0\}$. If a face of $\sigma$ is also a face of an earlier cone, then the dual face of $K'$ has a vertex with a smaller value at $z$ than $p_\sigma$, so it has an edge at $p_\sigma$ on which the value decreases. Hence each common face of $\sigma$ with an earlier cone omits some $i\in D_\sigma$. Put
\[
 b_\sigma=\prod_{i\in D_\sigma}x_i,\qquad c_\sigma=\prod_{i\in\sigma\setminus D_\sigma}x_i .
\]
By what we have just seen $b_\sigma$ vanishes on all cones before $\sigma$. In the same way $c_\sigma$ vanishes on all cones after $\sigma$. If $f\in R$ vanishes on all cones before $\sigma$, then $f^\sigma$ is divisible by $\prod_{i\in D_\sigma}x_i^\sigma$, and we can subtract a multiple of $b_\sigma$ to make $f$ vanish on $\sigma$ too. So the $b_\sigma$ are a basis of $R$ over $S$, and so are the $c_\sigma$. The matrix $L(b_\sigma c_\tau)$ is triangular with the diagonal entries $1/d_\sigma$. So it is invertible over $S$. Modulo $S_+$ it is the matrix of the pairings in (b).

(c) By (b) the symmetric matrix $L(b_\sigma b_\tau)$ is invertible over $S$ as well. Evaluate it at $tz$ for $0\le t\le1$. The number of negative squares does not depend on $t$. For $t=1$ the form is the pullback of the diagonal form with entries $1/(d_\sigma\prod_{i\in\sigma}x_i^\sigma(z))$ under the matrix $b_\sigma^\tau(z)$, which is triangular with nonzero diagonal entries. For even $m$ the sign of the entry is $(-1)^{|D_\sigma|}$. Since $b_\sigma$ has degree $|D_\sigma|$, there are $\sum_{j\text{ odd}}b_j$ negative squares. For $t=0$ we have the form $\deg(fg)$ on $A$. There $A_j\oplus A_{m-j}$ with $j<m/2$ contributes $b_j$ negative squares. By (b) $b_j=b_{m-j}$. So the number for $A_{m/2}$ is $b_1-1$ if $m=2$ and $2b_1-1-b_1$ if $m=4$.
\end{proof}

\subsection{Links and volumes}\label{s:links}

Let $\Sigma_i$ be the \emph{link} of the ray of $a_i$: the projections to $a_i^\perp$ of all cones that contain $a_i$. It is the normal fan of the facet of $K'$ with normal $a_i$. On its rays we use the projections of the $a_j$. For $f\in R$ restrict the polynomials $f^\sigma$ with $\sigma\ni a_i$ to $a_i^\perp$. They fit together to a function $r_if$ in the ring of $\Sigma_i$, since polynomials that agree on a face containing $a_i$ agree on its span. This is a ring homomorphism, and it maps linear forms to linear forms. For $j\ne i$ it maps $x_j$ to the function $x_j$ of the link if $a_i,a_j$ span a cone and to zero otherwise. In $L(x_if)$ the factor $x_i^\sigma$ cancels. Restricting to $a_i^\perp$ we get
\begin{equation}\label{e:link}
 \deg(x_if)=\frac1{|a_i|}\deg_i(r_if)\quad(f\in A_{m-1}),\quad \deg(x_ix_jf)=\frac1{|a_i\wedge a_j|}\deg_{ij}(r_{ij}f)\quad(f\in A_{m-2}),
\end{equation}
where $i\ne j$ span a cone and $r_{ij}$ is the restriction to the link of this cone. If they do not span a cone, then $x_ix_j=0$.

Let $h\in R$ be conewise linear and convex. It is the support function of the polytope $K=\operatorname{conv}\{h^\sigma\}\subset V^*$, which can have smaller dimension than $m$. For $y\ne0$ let $K_y$ be the face of $K$ on which $y$ is maximal. Then $r_ih$ is, up to a linear form, the support function of the face $K_{a_i}$. We have
\begin{equation}\label{e:vol}
 \deg(h^m)=m!\operatorname{vol}_m(K).
\end{equation}
To see this, translate $K$ such that $0$ is in its relative interior. This changes $h$ by a linear form. By induction on $m$ and \eqref{e:link}
\[
 \deg(h^m)=\sum_ih(a_i)\deg(x_ih^{m-1})=(m-1)!\sum_i\frac{h(a_i)}{|a_i|}\operatorname{vol}_{m-1}(K_{a_i}).
\]
If $K$ has dimension $m$, then the normals of its facets are among the rays, since $h$ is linear on the cones of $\Sigma$, and the sum is $m$ times the sum of the volumes of the pyramids from $0$ over the facets. If $K$ has smaller dimension, then $h(a_i)>0$ implies that $K_{a_i}$ is a proper face of $K$, and all terms vanish.

We also need a remark for $m=2$. Let $k,l\in R$ be conewise linear and convex, and let $k$ be strictly convex. Then
\begin{equation}\label{e:mixed}
 \deg(kl)\ge0,\quad\text{and}\quad\deg(kl)>0\ \text{ if $l$ is the support function of a segment.}
\end{equation}
Indeed after a translation $k(a_i)>0$ for all $i$, and $\deg(kl)=\sum_ik(a_i)\deg(x_il)$, where by \eqref{e:link} and \eqref{e:vol} $\deg(x_il)$ is $1/|a_i|$ times the length of a face of the polytope of $l$. For a segment the two normals are rays, since $l$ is conewise linear, and they give positive terms.

\subsection{The matrix of support numbers}\label{s:matrix}

Let $K\subset V^*$ be a polytope of dimension $m$ with support function $h$ and normal fan $\Delta$. Let $\Sigma$ be a simplicial fan that refines $\Delta$ and is the normal fan of a simple polytope. The \emph{carrier} of a cone of $\Sigma$ is the smallest cone of $\Delta$ that contains it. A ray of $\Sigma$ is \emph{visible} if its carrier has dimension one or two. Consider the symmetric matrix
\[
 M_{ij}=\deg(h^{m-2}x_ix_j),
\]
whose rows and columns are indexed by all rays of $\Sigma$.

\begin{alemma}\label{l:matrix}
Let $2\le m\le4$. Then $M$ has exactly one positive eigenvalue. Its kernel consists of the vectors that agree on the visible rays with the values $l(a_i)$ of a linear form $l$ on $V$ and are arbitrary on the other rays.
\end{alemma}
\begin{proof}
Since linear forms are zero in $A$, we have
\begin{equation}\label{e:row}
 \sum_jM_{ij}\,a_j=0\qquad\text{for each }i .
\end{equation}
For $i\ne j$ formulas \eqref{e:link} and \eqref{e:vol} give
\begin{equation}\label{e:entry}
 M_{ij}=\frac{(m-2)!\operatorname{vol}_{m-2}(K_{ij})}{|a_i\wedge a_j|}
\end{equation}
if $a_i,a_j$ span a cone, where $K_{ij}$ is the face of $K$ on which both $a_i$ and $a_j$ are maximal, and $M_{ij}=0$ otherwise. The dimension of $K_{ij}$ is $m$ minus the dimension of the carrier of this cone. So $M_{ij}\ge0$, and $M_{ij}>0$ if and only if $a_i$ and $a_j$ are neighbours on a cone of $\Delta$ of dimension two. If $a_i$ is not visible, then its row is zero, by \eqref{e:row} also on the diagonal.

\emph{Reduction to fans without new rays.} Let $a_k$ have a carrier of dimension two, with the neighbours $a_i$ and $a_j$ on it. Then $a_k=\lambda a_i+\mu a_j$ with $\lambda,\mu>0$. By \eqref{e:row} $M_{ki}=-\lambda M_{kk}$ and $M_{kj}=-\mu M_{kk}$. So $M_{kk}<0$, and the row of $k$ in $My=0$ says $y_k=\lambda y_i+\mu y_j$. Eliminate the variable $y_k$, that is, take the Schur complement. This removes one negative square. It keeps \eqref{e:row} for the other rays. It changes no entry off the diagonal except the one for $i,j$. That entry was zero and becomes $M_{ki}M_{kj}/(-M_{kk})$. This is the value in \eqref{e:entry} for $i,j$ as neighbours, because $|a_i\wedge a_k|=\mu|a_i\wedge a_j|$ and $|a_k\wedge a_j|=\lambda|a_i\wedge a_j|$. After all $a_k$ with a carrier of dimension two have been eliminated, the entries off the diagonal depend only on $K$, and by \eqref{e:row} so do the diagonal entries. So if the lemma holds for one $\Sigma$ all of whose rays are rays of $\Delta$, then it holds for every $\Sigma$.

Such a $\Sigma$ exists. Change the right sides $h(a_i)$ of the facet inequalities of $K$ by small generic amounts. The new polytope is simple and still has all facets. A vertex of it lies on $m$ facets with independent normals. For small changes the point where the old hyperplanes with these normals meet lies in $K$, because there are finitely many choices of $m$ normals and the points depend continuously on the right sides. So it is a vertex of $K$, and the new normal cone lies in an old one.

\emph{Induction.} For $m=2$ the matrix belongs to the form of Lemma~\ref{l:degree}(c) on $A_1$, which is nondegenerate of dimension $b_1$ with $b_1-1$ negative squares. All rays are visible. This proves the lemma. Let $m\ge3$ and suppose that all rays of $\Sigma$ are rays of $\Delta$. Translate $K$ such that $h_i=h(a_i)>0$ for all $i$. We identify a vector $y=(y_j)$ with the function $\sum_jy_jx_j$, which has these values on the rays, and in particular $h$ with the vector $(h_j)$. Consider the forms
\[
 B_i(y,y')=\deg(x_i\,h^{m-3}\,y\,y').
\]
By \eqref{e:link} $B_i$ is the form of the lemma for the facet $K_{a_i}$ and the fan $\Sigma_i$, divided by $|a_i|$ and applied to $r_iy$ and $r_iy'$. The fan $\Sigma_i$ can have rays that are not visible, but the induction hypothesis covers this. So $B_i$ has at most one positive square. Moreover $B_i(h,y)=(My)_i$, and $B_i(h,h)=(Mh)_i>0$ by \eqref{e:vol} for the facet. Therefore
\begin{equation}\label{e:cs}
 B_i(y,y)\le\frac{(My)_i^2}{(Mh)_i}.
\end{equation}
If $(My)_i=0$ and $B_i(y,y)=0$, then $r_iy$ is in the kernel of the form of the link, because this form is negative semidefinite on the orthogonal complement of $r_ih$ and vanishes there only on its kernel.

Let $D$ be the diagonal matrix with the entries $D_{ii}=(Mh)_i/h_i>0$. If $My=\lambda Dy$, then multiplying \eqref{e:cs} by $h_i$ and adding gives
\[
 \lambda\,y^{\mathsf T}Dy=y^{\mathsf T}My=\sum_ih_iB_i(y,y)\le\sum_ih_i\frac{\lambda^2D_{ii}^2y_i^2}{(Mh)_i}=\lambda^2\,y^{\mathsf T}Dy .
\]
So $\lambda\le0$ or $\lambda\ge1$. On the other hand, since $Dh=Mh$,
\[
 y^{\mathsf T}(D-M)y=\sum_{i<j}M_{ij}h_ih_j\Bigl(\frac{y_i}{h_i}-\frac{y_j}{h_j}\Bigr)^2\ge0 .
\]
The rays and the two-dimensional cones of $\Delta$ form the graph of a polytope, which is connected. So equality holds only for multiples of $h$. Hence no $\lambda$ is larger than $1$, and $\lambda=1$ occurs once, for $y=h$. So $D^{-1/2}MD^{-1/2}$ has exactly one positive eigenvalue, and so has $M$.

Now let $My=0$. Then $\sum_ih_iB_i(y,y)=y^{\mathsf T}My=0$, and all terms are at most zero by \eqref{e:cs}. So they all vanish, and $r_iy$ is in the kernel of the form of the link for each $i$. By induction $r_iy$ agrees with a linear form on the visible rays of $\Sigma_i$. Let $l_i$ be the linear form on $V$ with the same restriction to $a_i^\perp$ and with $l_i(a_i)=y_i$. A ray $a_j$ gives a visible ray of $\Sigma_i$ if and only if $a_i,a_j$ span a cone whose carrier has dimension at most three. So $l_i$ has the value $y_i$ at $a_i$ and the value $y_j$ at all these $a_j$. Let $a_i,a_j$ span a cone of $\Delta$ of dimension two. Each cone of $\Delta$ of dimension three that contains it has a cone $a_i,a_j,a_k$ of $\Sigma$ in it, and $l_i$ and $l_j$ both have the value $y_k$ at $a_k$. The vectors $a_k$ obtained in this way span $V$ together with $a_i$ and $a_j$, because modulo $a_i,a_j$ they are on all the rays of a complete fan. So $l_i=l_j$. Since the graph is connected, all $l_i$ are equal to one linear form $l$, and $y_i=l(a_i)$ for all $i$. Conversely the vectors in the lemma are in the kernel by \eqref{e:row}, since the rows and columns of the rays that are not visible are zero.
\end{proof}

\subsection{Positivity in dimension four}

\begin{alemma}\label{l:positive}
Let $m=4$ in Section~\ref{s:matrix}. Let $\eta\in A_2$ satisfy $h\eta=0$ in $A_3$ and $\deg(\eta\,x_iy)=0$ for every ray $a_i$ that is not visible and every $y\in A_1$. Then $\deg(\eta^2)\ge0$, with equality only for $\eta=0$.
\end{alemma}
\begin{proof}
Write $\langle f,g\rangle=\deg(fg)$ on $A_2$. Let $s$ be the number of visible rays, and let $t$ and $u$ be the numbers of rays with a carrier of dimension three and four. By Lemma~\ref{l:degree} this form is nondegenerate with $s+t+u-5$ negative squares. We find that many negative squares outside the space of all $\eta$. Translate $K$ such that $h_i=h(a_i)>0$ for all $i$. Let $h'$ be the support function of $K'$. It is strictly convex on $\Sigma$.

We use the following fact. Let $G$ be a symmetric matrix whose entries off the diagonal are nonnegative, let $p$ be a vector with positive entries, and let $J$ be a set of indices with $(Gp)_i=0$ for $i\in J$. Suppose that each $i\in J$ is joined to an index outside $J$ by a path along positive entries of $G$. Then $G$ is negative definite on the vectors supported on $J$. Indeed for such a vector $y$
\[
 -y^{\mathsf T}Gy=\sum_{i<j}G_{ij}p_ip_j\Bigl(\frac{y_i}{p_i}-\frac{y_j}{p_j}\Bigr)^2 ,
\]
and this is zero only for $y=0$.

\emph{The visible rays.} For $x,y\in A_1$ we have $\langle hx,hy\rangle=\deg(h^2xy)$. This is the form of Lemma~\ref{l:matrix}. Its rank is $s-4$. So $hA_1$ contains a subspace $E_1$ on which $\langle\cdot,\cdot\rangle$ is nondegenerate with one positive and $s-5$ negative squares.

\emph{Carriers of dimension four.} Let $J_4$ be the set of these rays. For $i\in J_4$ all cones that contain $a_i$ lie in one maximal cone of $\Delta$, on which $h$ is linear. So $hx_i=0$ in $A$. Apply the fact to $G_{ij}=\deg(h'^2x_ix_j)$, $p=(h_i)$ and $J=J_4$. The entries off the diagonal are given by \eqref{e:entry} for $h'$ and are positive for all pairs that span a cone of $\Sigma$, and the graph of $\Sigma$ is connected. For $i\in J_4$ we have $(Gp)_i=\deg(h'^2x_ih)=0$. So the $h'x_i$ with $i\in J_4$ span a negative definite space $E_2$ of dimension $u$. It is orthogonal to $hA_1$, since $hx_i=0$.

\emph{Carriers of dimension three.} Let $J_3$ be the set of these rays. By Lemma~\ref{l:matrix} the rows of $M$ for $i\in J_3$ are zero. So the elements $hx_i$ with $i\in J_3$ are orthogonal to $hA_1$ and to each other. They are orthogonal to $E_2$ too. Apply the fact to $G_{ij}=\deg(hh'x_ix_j)$, $p=(h_i)$ and $J=J_3$. For $i\in J_3$ we have $(Gp)_i=\deg(h^2x_ih')=0$, since the row of $M$ is zero. For $i\ne j$ we have $G_{ij}\ge0$ by \eqref{e:link} and \eqref{e:mixed}. If the carrier of the cone of $a_i,a_j$ has dimension three, then the function $h$ restricted to the link of this cone is the support function of an edge of $K$, up to a linear form, and $G_{ij}>0$ by \eqref{e:mixed}. Now $\Sigma$ triangulates each three-dimensional cone of $\Delta$. In this triangulation each ray in the interior is joined to the boundary by a path all of whose edges have a carrier of dimension three. So the matrix $\langle hx_i,h'x_j\rangle$ with $i,j\in J_3$ is negative definite. In particular the $hx_i$ are linearly independent. They span a space $E_3$ of dimension $t$ on which the form is zero.

\emph{End of the proof.} Let $W$ be the orthogonal complement of $E_1\oplus E_2$. The form is nondegenerate on $W$ with $(s+t+u-5)-(s-5)-u=t$ negative squares. The space $E_3\subset W$ is isotropic of dimension $t$. So on the orthogonal complement of $E_3$ in $W$ the form is positive semidefinite, and its kernel there is $E_3$. By assumption $\eta$ is orthogonal to $hA_1$ and to all $h'x_i$ with $i\in J_3\cup J_4$. So $\eta$ is in this complement, and $\langle\eta,\eta\rangle\ge0$. If $\langle\eta,\eta\rangle=0$, then $\eta=\sum_{i\in J_3}c_ihx_i$. Since $\langle\eta,h'x_j\rangle=0$ for $j\in J_3$ and the matrix $\langle hx_i,h'x_j\rangle$ is invertible, $\eta=0$.
\end{proof}

\subsection{Conclusion}

Let $Q\subset\R^5$ be as in Section~\ref{s:polygons}, with the vertices $v_i$, the fan $\Delta$ and the gauge $h$. Then $\Delta$ is the normal fan of $K=Q^\circ$, and $h$ is the support function of $K$. As we saw in the proof of Lemma~\ref{l:matrix}, there is a simplicial fan $\Sigma$ that refines $\Delta$, has the same rays, and is the normal fan of a simple polytope. On the rays we take $a_i=v_i$. The fan $\Sigma$ triangulates each polygon of $Q$ by diagonals. Let $B$ be the ring of piecewise polynomials for this triangulation of the cones over the polygons, as in Section~\ref{s:polygons}. We prove \eqref{e:B3}.

Let $w$ be a linear functional on $B_3$ that vanishes on $S_1B_2+hB_2$. The restriction $R\to B$ is a surjective ring homomorphism, so $w$ is also a functional on $R_3$. It vanishes on $S_1R_2+hR_2$, and it is zero on each monomial whose support does not span a cone over a part of a polygon. Since $w$ vanishes on $S_1R_2$, it is a functional on $A_3$. By Lemma~\ref{l:degree}(b) with $m=5$ there is a $\xi\in A_2$ with $w(f)=\deg(\xi f)$ for all $f\in A_3$. Since $w$ vanishes on $hR_2$, the same lemma gives $h\xi=0$ in $A_3$.

Fix a vertex $v_i$ and let $\eta_i=r_i\xi$, which is an element of degree two for the link $\Sigma_i$. The dimension of the link is four. The function $r_ih$ is, up to a linear form, the support function of the facet $K_{v_i}$ of $K$, and $\Sigma_i$ refines the normal fan of this facet. We check the assumptions of Lemma~\ref{l:positive}. First, $(r_ih)\eta_i=r_i(h\xi)=0$. Second, consider a ray of $\Sigma_i$, given by a vertex $v_j$. Its carrier has dimension $c$ if the smallest face of $Q$ that contains $v_i$ and $v_j$ has dimension $c$. So if the ray is not visible, then $v_i$ and $v_j$ lie in no common polygon, and $w(x_ix_jx_k)=0$ for all $k$. Every $y$ of degree one for the link is $r_i$ of a combination of the $x_k$ with $k\ne i$. So by \eqref{e:link} $\deg_i(\eta_i\,x_j\,y)=0$.

Hence $\deg_i(\eta_i^2)\ge0$ for each $i$. Since $h=\sum_ix_i$, formula \eqref{e:link} gives
\[
 0=\deg(h\,\xi^2)=\sum_i\frac{1}{|v_i|}\deg_i(\eta_i^2).
\]
So all terms are zero, and all $\eta_i$ are zero by Lemma~\ref{l:positive}. Then $w(x_if)=\deg(x_i\xi f)=\deg_i(\eta_i\,r_if)/|v_i|=0$ for all $f\in R_2$ and all $i$. These products span $R_3$. So $w=0$, which proves \eqref{e:B3}.\hfill$\square$

\begingroup\small\raggedright

\endgroup
\end{document}